\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}

\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[letterpaper,margin=1.02in,headheight=15pt]{geometry}
\usepackage{xcolor,fancyhdr}
\definecolor{ink}{HTML}{163953}
\definecolor{teal}{HTML}{036664}
\usepackage[colorlinks=true,linkcolor=teal,urlcolor=teal,citecolor=teal,pdfauthor={Tom
Light},pdftitle={The second-order term in planar Liouville first passage percolation}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\ind}{\mathbf{1}}

\newcommand{\Lip}{\operatorname{Lip}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\LL}{\mathcal L}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\numberwithin{equation}{section}
\allowdisplaybreaks[2]
\begin{document}
\newcommand{\av}{\mathop{\rm avg}}
\newcommand{\osc}{\mathop{\rm osc}}
\newcommand{\eps}{\varepsilon}
\newcommand{\D}{\Delta}
\begin{center}
{\LARGE\bfseries\color{ink}The second-order term in planar\\[3pt] Liouville first passage percolation\par}
\vspace{8pt}
{\large Tom Light\par}
\vspace{3pt}{\small\sffamily\color{teal}December 30, 2026}
\end{center}
\begin{abstract}
Let $\lambda(t)$ be the exponent of the median crossing length in
planar Liouville first passage percolation with weight $e^{t h_\varepsilon^*}$,
where $h_\varepsilon^*$ is the heat regularization of the whole-plane
Gaussian free field. We prove that
$\lambda(t)=\kappa t^{4/3}-t^2+o(t^2)$ as $t\downarrow0$,
where $\kappa$ is the planar white-noise action constant in
\eqref{op}. The quadratic term has two equal contributions.
One comes from the spatial variance of the field along a path.
The other comes from the covariance lost when a smoothed tangent is
replaced by its norm. We recover the latter by a linear perturbation
of the slope. For the Hausdorff dimension $d_\gamma$ of the Liouville
quantum gravity metric this yields
$d_\gamma=2+2^{-1/3}\kappa\gamma^{4/3}+o(\gamma^2)$.
\end{abstract}
\section{Setting and statement}
Let $h$ be the centered whole-plane Gaussian free field (GFF) pinned to
have average zero on the unit circle. Its covariance kernel in the
distributional sense is
\[
 C_h(z,w)=\log\frac{\max(1,|z|)\max(1,|w|)}{|z-w|},
 \qquad z,w\in\mathbb R^2 .
\]
Use $h_\varepsilon^*=h*p_\varepsilon$ with
$p_\varepsilon(z)=(\pi\varepsilon^2)^{-1}e^{-|z|^2/\varepsilon^2}$.
Let $\mathcal P$ be the rectifiable left-to-right crossings of
$[0,1]^2$ within the square. For fixed $t>0$ define $\lambda(t)$ by
\[
 \operatorname{med}\left(\inf_{P\in\mathcal P}
 \int_P e^{t h_\varepsilon^*(z)}\,|dz|\right)
 =\varepsilon^{\lambda(t)+o(1)}\qquad(\varepsilon\downarrow0).
\]
Existence follows from \cite[Proposition 1.1]{DG}. Their piecewise
smooth paths yield the same infimum. For a fixed continuous positive
density on a square, inscribed polygons stay in the square and recover
length by uniform continuity and refinement. For $0<\gamma<2$
let $d_\gamma=\dim_{\rm H}(\mathbb C,D_h^\gamma)$ almost surely,
where $D_h^\gamma$ is the Liouville quantum gravity (LQG) metric
of \cite[Section 1]{GP}. The relation we use is
\begin{equation}\label{identity}
 t=\gamma/d_\gamma,\qquad
 \lambda(t)=1-\frac{2+\gamma^2/2}{d_\gamma}.
\end{equation}
Indeed \cite[(1.9)]{DG} gives $Q(\gamma/d_\gamma)=2/\gamma+\gamma/2$
with $\lambda(t)=1-tQ(t)$, and \cite[Corollary 1.7]{GP} identifies
the dimension. We use $d_\gamma\ge2$ from \cite[Section 1.3]{DG}.

For each integer $m\ge0$ let $V_m$ consist of real functions on $[0,1]$ vanishing at the endpoints and
affine on the dyadic intervals of length $2^{-m}$. Write
\[
 E(f)=\frac12\int_0^1 |f'|^2,\qquad
 G(f)=\sqrt{2\pi}\int_0^1\int_0^{f(x)}W(dx,dy),\qquad
 A_m=\E\sup_{f\in V_m}(G(f)-E(f)),
\]
where $W$ is white noise with control $dx\,dy$. The oriented integral
uses the integrand $\ind_{\{0<y<f(x)\}}-\ind_{\{f(x)<y<0\}}$. Thus
$\E(G(f)-G(g))^2=2\pi\|f-g\|_1$. By Otto and Palmieri \cite[Theorem 1]{OP},
\begin{equation}\label{op}
 A_m=\kappa m\log 2+O(1),\qquad \kappa=(2\pi)^{2/3}a^*>0 .
\end{equation}
Here $a^*$ is the constant in \cite[Theorem 1]{OP}. Under isotropic
dilation by $2^m$, both the noise integral and energy scale by $2^m$.
This converts the action to their unit-mesh action per unit length.
Rescaling heights by $c=(2\pi)^{1/3}$ then gives the common factor
$\sqrt{2\pi c}=c^2$. Their bound $\E\exp((|R|/C)^{3/2})\le e$
for the difference $R$ between the unit-noise optimum per unit length and $a^*\log(2^m)$
implies $\E|R|\le C$ by Jensen.

\begin{theorem}\label{main}
As $t\downarrow0$ and $\gamma\downarrow0$, respectively,
\begin{align}
 \lambda(t)&=\kappa t^{4/3}+O(t^2\log(1/t)), \label{main1}\\
 d_\gamma&=2+2^{-1/3}\kappa\gamma^{4/3}+O(\gamma^2\log(1/\gamma)).\label{main2}
\end{align}
\end{theorem}

Our principal result is Theorem~\ref{exact}. In the same normalization it gives
\[
 \lambda(t)=\kappa t^{4/3}-t^2+o(t^2),\qquad
 d_\gamma=2+2^{-1/3}\kappa\gamma^{4/3}+o(\gamma^2).
\]
The small-parameter manuscripts \cite{weak,constant} report the leading
term. We use their planar Brownian action formulation and the idea of
comparing blocks of scales. We derive the estimates from \eqref{op}
and the Liouville first passage percolation (LFPP) identification \eqref{identity}. The expansion concerns
the limit at zero. For bounds on the dimension at general $\gamma$
see \cite[Section 1]{bounds}.

\paragraph{Guide to the proof.}
Sections~\ref{clip}--\ref{restore} prove
Theorem~\ref{main} from these inputs. Put $n=\lceil t^{-2/3}\rceil$.
In a block of order $n$ dyadic scales the gain from optimizing the path
is of order $n^{-1}$. A comparison with a white-noise action estimates
this gain to order $n^{-2}\log n$. The comparison requires a bound on
the slopes of near optimizers. Small gaps between scale blocks allow
us to join paths. We randomize the gaps to bound lengths from below.

To keep the next term, we use longer blocks with
$m\asymp n(\log n)^3$ bands. Put $b=\kappa t^{4/3}m\log2$ and
$v=t^2m\log2$. The target for the logarithm of the length factor is
$-b+v+o(v)$. There are two difficulties. First $b^2/v$ diverges,
so the fourth power of slope and the mixed term of slope and field
must be evaluated. Second, a Gaussian comparison that discards
one component of a vector misses half of $v$.
Sections~\ref{second}--\ref{join2} address the first difficulty,
yielding Theorem~\ref{negative}. Its proof stops at $-b+v/2$
as a lower bound to the stated accuracy. Section~\ref{end} records
a consequence that already follows from this bound.
Sections~\ref{supp}--\ref{full} compute the missing contribution
and match the two bounds.

\paragraph{Notation and Gaussian estimates.}
Logarithms are natural except $\log_2$. Constants $c,C>0$ may change
between occurrences. For $r\in\R$ put $r_+=\max(r,0)$.
We write $\av_I u=|I|^{-1}\int_I u(x)\,dx$ and
$\|u\|_{L^p(\mu)}=(\int |u|^p\,d\mu)^{1/p}$ for $1\le p<\infty$,
with the essential supremum for $p=\infty$. Norms without a measure
use Lebesgue measure unless normalized explicitly.
A pinned graph on $I=[a,b]$ has $f(a)=f(b)=0$.
Its Lipschitz constant is $\Lip(f)=\sup_{x\ne y}|f(x)-f(y)|/|x-y|$.
For a partition, $\Pi f$ equals $\av_J f$ on each cell $J$.
A white noise of control $\mu$ is a centered Gaussian linear map
$W$ on $L^2(\mu)$ with $\E W(u)W(v)=\int uv\,d\mu$.
Different representations of the noise use the indicated control
measure. Independence is specified when processes are added.

We use Gaussian concentration in the following form. For a functional
$T$ of standard Gaussian coordinates which changes by at most $L\|z\|_2$
under translation by $z$, one has
\[
 \PP(|T-\E T|>s)\le 2\exp(-s^2/(2L^2)).
\]
In particular $L=\sup_i(\E X_i^2)^{1/2}$ works for the maximum of
centered Gaussian coordinates $X_i$ with deterministic offsets.
The same tail gives $|\E T-\operatorname{med}T|\le C L$.
For a short proof, let $X,Y$ be independent standard Gaussian
vectors and $Y_s=sX+\sqrt{1-s^2}Y$. Differentiating
$\E[T(X)e^{aT(Y_s)}]$ by Gaussian integration by parts and
integrating $s$ from zero to one gives, for $a>0$,
\[
 \operatorname{Cov}(T(X),e^{aT(X)})
 =a\int_0^1\E\big[e^{aT(Y_s)}\nabla T(X)\cdot\nabla T(Y_s)\big]\,ds
 \le aL^2\E e^{aT(X)} .
\]
One may first convolve $T$ with a smooth compactly supported probability
density at scale $\epsilon$ and let $\epsilon\downarrow0$.
Divide by $\E e^{aT(X)}$ and integrate in $a$ to get
$\log\E e^{a(T-\E T)}\le a^2L^2/2$. Apply Markov at $a=s/L^2$
to each sign.
The finite dimensional inequality extends by conditional expectation
on the first $k$ standard coordinates and convergence as $k\to\infty$.
For $N$ centered Gaussian variables of variance at most $L^2$, a union
bound and integration give $\|\max_i|X_i|\|_{L^2(\PP)}\le CL\sqrt{\log(2N)}$.

For clarity, if $d_X^2(i,j)=\E(X_i-X_j)^2\le d_Y^2(i,j)$
for centered Gaussian families, then for deterministic numbers $c_i$,
\[
 \E\sup_i(X_i+c_i)\le \E\sup_i(Y_i+c_i).
\]
For a finite set take independent copies and interpolate
$Z(s)=\sqrt{1-s}X+\sqrt{s}Y+c$.
For $\beta>0$ the derivative of
$\E\beta^{-1}\log\sum_i e^{\beta Z_i(s)}$ equals
$\frac{\beta}{4}\E\sum_{i,j}\pi_i\pi_j(d_Y^2-d_X^2)(i,j)$
by Gaussian integration by parts, where
$\pi_i=e^{\beta Z_i}/\sum_j e^{\beta Z_j}$.
Let $\beta\to\infty$. We pass to countable dense families by
increasing finite maxima with one common label. On fixed finite
meshes continuity of the strip noises follows from the increment
bound in the knot coordinates, by the summable binary net estimate
used in \eqref{resnet}.

\section{Small slopes for the Brownian action}\label{clip}
We will use the following elementary form of the John--Nirenberg bound. If $v$ is scalar or vector valued on an interval and
\begin{equation}\label{bmo}
 \av_J|v-\av_Jv|^2\le M^2
\end{equation}
for all dyadic subintervals including the whole interval, then on any such $J$, the relative measure
of $\{|v-\av_J v|>uM\}$ is at most $Ce^{-cu}$. To see this, stop at maximal dyadic subintervals where
the average of $|v-\av_J v|$ exceeds $2M$. They occupy at most half of $J$, and each new mean differs
by at most $4M$ from the previous mean by the parent bound. Iterate and use dyadic differentiation.
The same proof applies to a finite dyadic martingale, using its terminal value.

\begin{lemma}\label{family}
For all sufficiently large $m$ there is a deterministic finite $\mathcal F_m\subset V_m$ containing zero such that
\begin{align}
 \log|\mathcal F_m|&\le Cm2^m,\qquad
 E(f)\le Cm,\qquad \Lip(f)\le C\sqrt{m\log m},\label{slopes}\\
 \E\max_{f\in\mathcal F_m}\{G(f)-E(f)\}&\ge A_m-C .\label{score}
\end{align}
\end{lemma}
\begin{proof}
We give the local estimate behind the slope restriction. Let $\Pi_j$ denote averaging over the dyadic
intervals of level $j$. Write $E_{\le j}(f)=\|\Pi_j f'\|_2^2/2$. For $0\le j\le r$,
\begin{equation}\label{split}
 \E\sup_{V_r}\{G-E+\tfrac12 E_{\le j}\}
 \le 2^{1/3} A_j+A_{r-j}\le A_r+C(j+1).
\end{equation}
Indeed decompose $f$ into its level $j$ interpolant and the pinned residuals on the subintervals.
Energy adds by orthogonality. The triangle inequality for the $L^1$ distance shows that the increment
variance of $G$ is bounded by that of the sum of independent copies on the components. Apply
Sudakov--Fernique comparison, with the same deterministic drift on both sides, and optimize
independently. On the coarse space, scaling the heights gives the factor $2^{1/3}$. Each fine interval
contributes its length times $A_{r-j}$. The last inequality follows from \eqref{op}. Section~1 gives
the comparison with drift.

On $E(f)\le R$, the variance of $G(f)$ is at most $C\sqrt R$ by the pinned Sobolev inequality. On
$E(f)\le 2R$ the expected supremum of $G$ is at most $2\theta R+\theta^{-1/3}A_r$ for any $\theta>0$.
Choosing $\theta$ small and using Gaussian concentration on successive energy shells gives, for $R\ge
C(r+1)$,
\begin{equation}\label{shell}
 \E\bigg(\sup_{V_r:\,E(f)>R}\{G(f)-E(f)/2\}\bigg)_+
 +\PP\{\exists f:\ E(f)>R,\ G(f)-E(f)/2\ge-1\}
 \le C e^{-cR^{3/2}} .
\end{equation}
Here and below we take suprema first over increasing finite subsets of a countable dense set.
Continuity on compact subsets of a fixed $V_r$ follows from the Gaussian increment bound in the knot
coordinates. In particular the unrestricted maximum has second moment $O((r+1)^2)$ by concentration on
the energy ball and integration of the same shell bounds.

\paragraph{Uniform local estimates.}
Use knot heights in $2^{-4m}\Z\cap[-m,m]$. The maximum over these pinned paths has expectation at
least $A_m-O(1)$. Indeed, restrict first to $E\le C_0m$ by \eqref{shell}. Rounding alters the
derivative in $L^2$ by $O(2^{-3m})$. To bound the expected noise error, refine the height mesh
repeatedly by two. At refinement $i$ the links have variance at most $C2^{-4m-i}$ and log count at
most $C(m+i)2^m$. The sum of the expected absolute maxima is $o(1)$.

Take $k=\lceil m/\log m\rceil$. Consider every dyadic interval of length $l\ge 2^{-m}$ and every pair
of mesh endpoint heights in $[-m,m]$. Subtract the chord and divide both coordinates by $l$. The
residual energy is then the original excess over the chord divided by $l$. The residual noise relative
to the chord divided by $l$ has the law of $G$ on $V_r$, $r=m+\log_2 l$. This follows by the
area-preserving shear along the chord and the isotropic rescaling. Put $j=\min(k,r)$.

For each pair of endpoints the following conclusions hold simultaneously outside an event of probability at most
\[
 C\exp(-c k^2/\sqrt m)+C\exp(-c m^{3/2}).
\]
\begin{enumerate}
\item A residual competitor of energy at most $2C_0m$ obtained by rounding the interior heights to the
original mesh, without the box restriction, has score at least $A_r-Ck$.
\item The supremum of $G-E+E_{\le j}/2$ is at most $A_r+Ck$.
\item Every residual of score at least $-1$ has energy at most $C_0m$.
\end{enumerate}
For the first claim round the ball $E\le C_0 m$ as above, allowing a shifted height grid at each
interior knot. Here the normalized mesh is at most $2^{-3m}$, so the rounding proof is unchanged with
$2^{-3m}$ in place of $2^{-4m}$. The restricted maximum has expectation at least $A_r-O(1)$ and its
Gaussian Lipschitz constant is $O(m^{1/4})$. For the second claim apply \eqref{split} and
concentration on that ball, then \eqref{shell} outside. The third follows from \eqref{shell}. A
rounded chord is feasible without the box restriction, and simultaneously for all tests has score at
least $-1$ with overwhelming probability by its $O(2^{-3m})$ noise variance and $O(2^{-4m})$ energy.
There are only $\exp(O(m))$ tests. Since $k^2/\sqrt m\gg m$, the total failure probability is
$o(m^{-10})$.

On this event take a maximizing path on the original grid. Its total energy is at most $C_0m$, by the
full-interval estimate and feasibility of zero. Its heights are $O(\sqrt m)$. Thus both local
competitors above fit inside $[-m,m]$ for large $m$, by their normalized energy bounds. Replacing on
the interval is allowed, so its actual local residual has score at least $\max(-1,A_r-Ck)$ and at most
$A_r+Ck$. Subtracting this lower bound from claim 2 shows that its first $j$ levels of residual energy
are at most $Ck$.

\paragraph{Controlling the maximum slope.}
Under uniform time on $[0,1]$ let $S_i=\Pi_i f'$ for this maximizing path. This is a deterministic
dyadic martingale once the path is fixed. On every atom at level $i$ the conditional mean square of
$S_{(i+k)\wedge m}-S_i$ is at most $Ck$ by the local bound. This also bounds the conditional mean
square for earlier terminal levels by orthogonality. Group levels into successive blocks of $k$,
shortening the last one. On a starting atom the increment $Z$ of the block has mean zero and, by
\eqref{bmo} applied on all descendants, conditional tail $C\exp(-cu/\sqrt k)$ at height $u$. Hence
\[
 \E_{\rm time}(e^{vZ}\mid\text{starting atom})\le e^{C v^2 k},
 \quad |v|\le c/\sqrt k .
\]
This follows by expanding the exponential and integrating the tail. Iteration with $v=\pm c/(2\sqrt
k)$ and a union bound over all $m$ terminal levels, shortening the last block separately at each
level, show that the fraction of times when some $|S_i|$ exceeds $C_1\sqrt{m\log m}$ is at most
$m^{-5}$ for $C_1$ large.

Stop at the first individual level exceeding the threshold and replace the path on each stopped atom
by its chord. The overshoot is at most $C\sqrt k$ since at each dyadic step the slope jump has this
bound by the conditional second moment and the equal weights of the two children. The total score lost
is at most $Cm\cdot m^{-5}$ by the uniform local score bound. Energy decreases. The family of all such
chord replacements of grid paths satisfying the resulting slope and energy bounds, together with zero,
has the stated cardinality since there are at most $2^{2^{m+1}}$ possible stopping sets. On the
exceptional event use zero and bound the loss by Cauchy--Schwarz and the second moment above. This
proves \eqref{score}.
\end{proof}

\section{Scale blocks and a Gaussian comparison}\label{strips}
Fix a nonnegative smooth radial nonincreasing function $K$ supported in the unit disk, with
$\|K\|_2=1$. For white noise with control $dy\,dr/r$ put
\[
 Z_i(z)=\int_{2^{-i}}^{2^{1-i}}\int_{\R^2}
       r^{-1}K((z-y)/r)\,W(dy,dr),\qquad X_m=\sum_{i=1}^m Z_i.
\]
These independent fields have variance $\log2$ each. Scaling lengths by $2^j$ turns $Z_{i+j}$ into a
copy of $Z_i$. Restrictions of $X_m$ to regions separated by more than two are independent. All fields
are stationary and isotropic.

\begin{lemma}\label{base}
For fixed $t>0$ and a fixed square of positive side length, the logarithm of its minimum internal
crossing cost in $e^{tX_m}|dz|$, divided by $m\log 2$, converges in probability to $-\lambda(t)$. On a
fixed box, except with probability $Ce^{-cm}$,
\begin{equation}\label{point}
 \sup_z\sum_{i\le m}|Z_i(z)|^2\le Cm,\qquad
 \max_{i\le m}2^{-i}\|\nabla Z_i\|_\infty\le C\sqrt m.
\end{equation}
The estimates hold on boxes of any fixed polynomial size in $m$.
\end{lemma}
\begin{proof}
For normalized gradient components the pointwise standard deviation is bounded and the increment
standard deviation is at most $C2^i|z-z'|$, by differentiating the kernels. On a grid of mesh $2^{-m}$
and its successive binary refinements, a Gaussian union bound at thresholds $C\sqrt m$ initially and
$C2^{-j}\sqrt{m+j}$ for the links of refinement $j$ gives the second bound. A chi-square tail on the
initial grid gives the first there. The gradient estimate extends it since $\sum_{i\le m}2^{2(i-m)}$
is bounded.

For the crossing identification, integration over all $r>0$ against zero-mass smooth tests realizes
the whole-plane GFF modulo constants. Indeed if $J$ is the radial autocorrelation of $K$, then
$\int_0^\infty[J(u/r)-J(1/r)]\,dr/r=-\log u$ for $u>0$. This follows by comparing cutoffs and using
$J(0)=1$, $J(\infty)=0$. Radial monotonicity permits integration against tests by the integrability of
the logarithm. Pin the field using the unit circle measure $\omega$. The difference of the heat field
at width $\eps=2^{-m}$ and $X_m$ has uniformly bounded variance on a fixed box. In detail, apply the
kernels to the translated heat density minus $\omega$. In $L^2(dy)$ the heat part for $r<\eps$ costs
at most $Cr/\eps$ by Young's inequality, and replacing it by point evaluation at $r\in[\eps,1]$ costs
at most $C\eps/r$ by translation. The circle part has squared norm $O(r)$ for $r\le1$ by its bounded
mass on arcs of size $r$. For $r>1$ use zero mass and the translation bound $C/r$. All squared bounds
integrate in $dr/r$. These estimates also justify the pinned construction by smooth approximation. The
increment standard deviation of the difference is at most $C|z-z'|/\eps$ by differentiating the heat
density below $\eps$ and the scale kernels above. The grid argument now gives a supremum
$O_{\PP}(\sqrt m)$ for the difference. It affects the logarithm of the cost by $o_{\PP}(m)$. The heat
log cost concentrates about its median on scale $O_t(\sqrt m)$, since the standard deviation at a
point bounds the Gaussian Lipschitz constant of the log cost divided by $t$. Use \cite[Proposition
1.1]{DG}. Rescaling to any fixed side length changes the cutoff by a constant factor, the logarithm by
a deterministic constant and the pinning by a tight additive Gaussian, which proves the claim.
\end{proof}

For the next estimates write $X=\sum_{i=1}^m a_i Z_i$ with deterministic weights $1\le a_i\le a_+\le
2$. In any orthonormal frame put $\mathcal T_I(f)=\int_I X(x,f(x))\,dx$. For a function $d$ extended
by zero outside its interval let
\[
 \mathcal R(d)=\int_{\R^2}\frac{|d(x)-d(y)|^2}{|x-y|^2}\,dx\,dy+\|d\|_2^2.
\]

\begin{lemma}\label{varcomp}
For all continuous graphs $f,g$ on $I$ the variance of $\mathcal T_I(f)-\mathcal T_I(g)$ is at most
$2\pi a_+^2\|f-g\|_1$. If $1\le |I|\le 2$, both graphs vanish at the endpoints and their slopes are
bounded by $\rho\le1$, then the variance is at least
\begin{equation}\label{loss}
 2\pi(1-C\rho^2)\|f-g\|_1-C\mathcal R(f-g)-C2^{-m}.
\end{equation}
\end{lemma}
\begin{proof}
Bound the weights by $a_+$ from above or by one from below. Let $H$ be the signed indicator of the
strip from $g$ to $f$. The difference of the integrals is the pairing of $H$ with $\partial_y X$. In
Fourier coordinates $(u,v)$, with Plancherel measure $du\,dv/(2\pi)^2$ and kernel $e^{-i(ux+vy)}$, the
unweighted covariance multiplier is
\[
 v^2\int_{2^{-m}}^1 r^2|\widehat K(ru,rv)|^2\,dr/r .
\]
Over all radii this equals $2\pi v^2/(u^2+v^2)$ by radial symmetry and $\|K\|_2=1$. This gives the
upper bound. The part $r>1$ costs at most $C\|H\|_1^2\le C\|f-g\|_2^2$ for the stated intervals, by
integrability of that multiplier. The part below $2^{-m}$ costs $C2^{-m}$ since its multiplier is
bounded by $C\min(1,2^{-2m}(u^2+v^2))$. Indeed average $\|H(\cdot+z)-H\|_2^2$ over $z\sim
N(0,2^{-2m}I_2)$ and use the bounded perimeters of the two signed subgraphs relative to the axis, or
integrate the vertical and horizontal translations of the subgraphs separately.

It remains to estimate the loss from $u^2/(u^2+v^2)$. Write
$F_v(x)=\int_{g(x)}^{f(x)}e^{-ivy}\,dy$ and $d=f-g$, extending $f,g$ by zero. For fixed $v\ne0$, integration in $u$ gives the form
\[
 \frac{|v|}{4}\int_{\R^2}e^{-|v||x-y|}|F_v(x)-F_v(y)|^2\,dx\,dy
\]
by the Fourier transform of the exponential kernel. Factoring $F_v(x)=e^{-ivg(x)}\int_0^{d(x)} e^{-ivz}\,dz$ yields
\[
 |F_v(x)-F_v(y)|\le |d(x)-d(y)|
  +|v|\rho |x-y|\min(|d(x)|,2/|v|).
\]
For the square of the first term integrate in $v$ to get the fractional seminorm in $\mathcal R$. For
the second term integrate first in $y$, using
$\int |v|^3 |x-y|^2 e^{-|v||x-y|}\,dy=4$, and then use $\int_\R\min(|d|,2/|v|)^2dv=C|d|$. This proves \eqref{loss}.
\end{proof}

From now on take
\begin{equation}\label{par}
 n=\lceil t^{-2/3}\rceil,\quad n/3\le m\le2n,\quad
 1\le a_i\le a_+=1+C_0\log n/n,\quad e_n=n^{-2}\log n .
\end{equation}
Here $C_0$ is fixed independently of $n$. In particular $t\asymp n^{-3/2}$. Write $E_I(f)=\int_I |f'|^2/2$.

\begin{lemma}\label{comparison}
For $1\le l=|I|\le2$ there is a finite family of pinned polygonal graphs on the mesh $l2^{-p}$, $p=m-\lceil20\log_2 n\rceil$, with
\[
 \Lip(f)\le C\sqrt{\log n/n},\qquad E_I(f)\le Cl/n ,
\]
such that
\begin{equation}\label{lin}
 \frac1l\E\max_f\{-t\mathcal T_I(f)-E_I(f)\}
 \ge \kappa t^{4/3}m\log2-C e_n.
\end{equation}
\end{lemma}
\begin{proof}
Divide both coordinates by $l$, the integrals and energy by $l$, and translate the interval. The
variance bounds become those on $[0,1]$ with absolute changes in $C$ only, since the leading variance
scales by $l^2$. Call the normalized line integral $X(f)$. Take $\rho=C_1\sqrt{\log n/n}$, with $C_1$
large. For large $n$ set $\sigma=\sqrt{1-C\rho^2}$ with $C$ large enough for \eqref{loss}. Use the
family $\mathcal F=(t\sigma)^{2/3}\mathcal F_p$ from Lemma~\ref{family}. Its slopes are at most $\rho$
and its energies at most $C/n$.

Let $Z$ be an independent centered Gaussian linear functional on $V_p$ with variance $C\mathcal R(f)$.
In an orthonormal basis $(e_i)$ for the derivative inner product $\int f'g'$, we have
\begin{equation}\label{tracecost}
 \sum_i \E Z(e_i)^2\le C(p+1).
\end{equation}
On every dyadic $J$ through level $p-1$ take the primitive vanishing at
zero of $|J|^{-1/2}(\ind_{J_{\rm left}}-\ind_{J_{\rm right}})$, using
the two children of $J$. The derivatives are orthonormal by nesting,
and there are $2^p-1=\dim V_p$ of them. A unit derivative norm tent supported on an interval of size
$d$ has $L^2$ norm at most $Cd$. Its squared translation difference in $L^2$ is bounded by
$C\min(d^2,h^2)$ at displacement $h$. Integrating against $dh/h^2$ gives $Cd$, summable at each level.

Let $R_f$ be independent centered Gaussians of variance $C2^{-m}$, independent of all else. For $u\in\R$ define the convex function
\[
 J(u)=\E\max_{f\in\mathcal F}
      \{-t X(f)+ut Z(f)+ut R_f-E(f)\}.
\]
By the lower variance comparison with sufficiently large constants in the two added variances and Sudakov--Fernique,
\[
 J(1)\ge \E\max_{\mathcal F}\{t\sigma G(f)-E(f)\}
 \ge (t\sigma)^{4/3}(A_p-C).
\]
For $J(2)$ first remove the independent $R_f$ at cost at most $Ct\sqrt{2^{-m}p2^p}$. Conditional on
$Z$, use the upper variance comparison with $a_+G$ and enlarge the family to all of $V_p$. If $v$
represents $Z$ in the derivative inner product, write $f=h+2tv$. Then
\[
 2tZ(f)-E(f)=2t^2\|v'\|_2^2-E(h).
\]
Conditionally on $v$, the process $G(h+2tv)-G(2tv)$ has the law of $G(h)$ by stationary increments.
The additive $G(2tv)$ has conditional mean zero. Thus
\[
 J(2)\le (ta_+)^{4/3}A_p+Ct^2(p+1)+Ct\sqrt{2^{-m}p2^p}.
\]
Convexity gives $J(0)\ge2J(1)-J(2)$. By \eqref{op} and \eqref{par} the total error is $O(e_n)$, since
$m-p=O(\log n)$ and $\rho^2=O(\log n/n)$. This proves \eqref{lin}.
\end{proof}

\section{A trace bound for field-dependent graphs}\label{trace}
Set $L=n^4$ and $\rho_*=C_2(\log n)/\sqrt n$, with any fixed $C_2$. We work within boxes of side
$O(L)$ and in any prescribed polynomial number of deterministic orthonormal frames with origins in
such a box. A high probability estimate in the block arguments below means that failure is at most
$n^{-D}$ for any fixed $D$ at the expense of constants. We can always use the estimates of
Lemma~\ref{base} on a larger fixed multiple of the box. In particular $\|X\|_\infty\le Cn$ and
$\|\nabla X\|_\infty\le C 2^m\sqrt n$ there.

\begin{lemma}\label{square}
With high probability, simultaneously for all graphs in these frames of Lipschitz constant at most $\rho_*$ and interval length $l\ge1$,
\[
 \frac1l\int_I |X(x,f(x))|^2\,dx\le C n\log n .
\]
\end{lemma}
\begin{proof}
Extend the graph constantly at its ends and cover the interval by at most $l+2$ consecutive unit
intervals with integer endpoints. We prove the result on each such unit interval using $L^2$ norms in
the horizontal variable. Write $X_{i,j}=\sum_{i<r\le j}a_r Z_r$ and let $\Pi_i$ denote conditional
averaging at mesh $2^{-i}$. On an event of high probability we have, simultaneously over the graphs
and indices,
\begin{align}
 \|\Pi_i X_{i,j}(\cdot,f)\|_2
   &\le C\big(\sqrt{\log n}+\sqrt{\rho_*}(j-i)^{3/4}\big),\label{fine}\\
 \|(1-\Pi_i)X_{h,i}(\cdot,f)\|_2&\le C\sqrt{\log n}\qquad(0\le h\le i).\label{coarse}
\end{align}

For \eqref{fine}, rescale one cell of width $2^{-i}$ to unit size. The field has $k=j-i$ bands.
Suppose the initial height is in a specified integer interval in these coordinates. The expected
supremum of the absolute line average over these graphs is bounded by
\begin{equation}\label{local}
 C\big(1+\sqrt{\rho_*}\,k^{3/4}\big)
\end{equation}
and the supremum has a Gaussian upper tail of bounded scale. In fact for a fixed graph the variance of
the integral is bounded by $C$ since the covariance in absolute value is bounded by
$C(1+\log_+(1/|x-y|))$ on the graph. This bound follows by summing just the scales of radius at least
$|x-y|/2$. For the mean, first fix the starting height and subtract the line integral on the
horizontal segment at this height. Interpolate the graph on the mesh $2^{-r}$,
$r=k+\lceil4\log_2(k+1)\rceil$. The expected interpolation error is bounded by $C2^{-r}2^k\sqrt{k+1}$
by the gradient estimate and its integrated tail. Make the starting height zero in graph coordinates,
and on a second unit interval extend linearly to zero. The energy is at most $C\rho_*^2$.
Lemma~\ref{varcomp}, the fact that extension only increases $L^1$ differences, and Gaussian comparison
bound the expected supremum for either sign by
\[
 C\inf_{\theta>0}\{\theta\rho_*^2+\theta^{-1/3}(r+1)\}
 \le C\sqrt{\rho_*}(k+1)^{3/4}.
\]
Here one rescales the doubled interval to unit length. To allow a variable initial height without a
factor depending on $k$, one can perform the comparison in a single step. Index each graph by its
initial height $v$ and residual $g=f-v$. Then $\|f_1-f_2\|_1\le |v_1-v_2|+\|g_1-g_2\|_1$. Use the
independent sum of a constant times a Brownian motion in $v$ on the unit interval and the subgraph
process of the extended residual. The common reference graph contributes only its expected absolute
integral. This proves \eqref{local}.

Round the initial height at each cell down to an integer in rescaled coordinates. These integers
change by at most two per step. If $M=2^i$, there are at most $C n^C M 5^M$ strings, including the
starting choices. For a fixed string the cell suprema are independent within each of five residue
classes because the fields use radii at most $2^{-i}$. The positive parts of their excess over
\eqref{local} have a bounded exponential moment of their squares with a small fixed coefficient. An
exponential Markov bound separately in each class shows that the sum of these squared excesses is at
most $C_D M\log n$, uniformly over the strings. Indeed the failure bound before the union is
$5\exp(CM-c C_D M\log n)$. This proves \eqref{fine}, including the union over frames, unit intervals
and scales.

For \eqref{coarse}, at level $r\le i$ take the supremum of $2^{-r}|\nabla Z_r|$ on every horizontal
cell of width $2^{-r}$ and a vertical window covering all corresponding graph points, of height
$4\cdot 2^{-r}$. For a prescribed rounded height this supremum has bounded mean and a bounded-scale
Gaussian tail by smoothness after dilation. The same string argument, using eight classes for the
range of $Z_r$, bounds its root mean square along the cells by $C\sqrt{\log n}$. In any finer $i$-cell
the oscillation of this field along the graph is at most $C2^{r-i}$ times that supremum. Summation in
$r$ yields \eqref{coarse}.

Finally, for a consecutive block of $k$ bands split it at its midpoint $i$. Project the entire sum
onto $\Pi_i$ and its orthogonal complement. In the first component use \eqref{fine} on the later half,
and in the second use \eqref{coarse} on the earlier half. If $R(k)$ is the maximum $L^2$ norm for
blocks of at most $k$ bands, over the same graphs, then
\[
 R(k)\le\sqrt2 R(\lceil k/2\rceil)+
 C\big(\sqrt{\log n}+\sqrt{\rho_*}\, k^{3/4}\big),\quad k\ge2 .
\]
For $k=1$ the same cell argument for $|Z_i|$ gives $R(1)\le C\sqrt{\log n}$. Iterating (or taking
dyadic upper endpoints) gives $R(m)\le C(\sqrt{m\log n}+\sqrt{\rho_*}\,m^{3/4})\le C\sqrt{n\log n}$.
This proves the lemma.
\end{proof}

\section{One-block length estimates}\label{single}
For $X$ as in \eqref{par} write $\LL(P)=\int_P e^{tX}\,|dz|$ and $b_m=\kappa t^{4/3}m\log 2$.

\begin{proposition}\label{singleT}
With high probability both of the following hold.
\begin{enumerate}
\item Every rectifiable path in $[-10L,10L]^2$ of endpoint distance $l\ge L$ has $\LL(P)\ge l(1-b_m-Ce_n)$.
\item For any prescribed polynomial number of segments in $[-6L,6L]^2$ of lengths $L/2\le l\le4L$,
there are polygonal graphs with the same endpoints, of slope at most $C\sqrt{\log n/n}$ in their
respective frames, of cost at most $l(1-b_m+Ce_n)$. Each edge has horizontal length at least $2^{-m}$.
\end{enumerate}
\end{proposition}

\begin{proof}[Proof of part 2]
Partition a segment into equal parts of length in $[1,2]$. Use independent choices of graph labels on
these parts from Lemma~\ref{comparison}, in the sense of a Cartesian product of possible paths. The
field is the same on all parts. The maximum of the sum of the linear scores equals the sum of their
maxima. The expected normalized score is at least $b_m-Ce_n$. Its Gaussian Lipschitz constant is at
most $Ct/\sqrt l$, by the bounded range and integrable horizontal covariance singularity along every
graph. Hence the score loss, simultaneously on the list, is at most $Ct\sqrt{\log n/l}=O(e_n)$ with
high probability. The chosen graph has average squared slope $O(1/n)$ and average fourth power $O(\log
n/n^2)$. Since $t\|X\|_\infty=O(n^{-1/2})$, expanding $e^{tX}$ to first order and using
$\sqrt{1+z^2}\le1+z^2/2$ costs in relative length at most
\[
 C t^2\,\av_I X(\cdot,f)^2+
 Ct\big(\av_I X(\cdot,f)^2\big)^{1/2}\big(\av_I |f'|^4\big)^{1/2}
 \le C e_n
\]
by Lemma~\ref{square}. The mesh assertion follows from the construction. This proves part 2.
\end{proof}

We prepare part 1 by controlling deviations on every subarc of a minimizing path. In the convex box
let $P$ be a minimizing path for any two endpoints, parametrized by Euclidean arclength. Such paths
exist by compactness, since the density is continuous and bounded away from zero on the box.
Indeed a minimizing sequence parametrized at constant speed has a
uniform Lipschitz bound, and weighted length is lower semicontinuous
under uniform convergence. To see the latter, take the supremum over
finite partitions of the sum of each chord length times the minimum
density on the corresponding subarc. Refinement and uniform continuity
recover the weighted length.
Every subarc minimizes for its own endpoints by substitution.

For an integrable $v$ on the time interval define
$\mathcal Mv(s)=\sup_{J\ni s}\av_J|v|$, using subintervals of positive length.
Then $|\{\mathcal Mv>u\}|\le3\|v\|_1/u$ for $u>0$.
Cover a compact subset of this set by finitely many witnessing
intervals, enlarging slightly within the time interval if needed.
Select disjoint intervals greedily in decreasing order of length.
Their triples cover the compact set, and their total length is at
most $\|v\|_1/u$. Take the supremum over compact subsets.

\begin{lemma}\label{arc}
With high probability, on every subarc of every such path, Euclidean length $S$ and chord length $l$ satisfy $S-l\le CS/n$.
\end{lemma}
\begin{proof}
Assume first $l\ge 2^{-m}n^{-4}$. The uniform bound on the density and the straight competitor give
$\delta=S-l\le CtnS$. Use the endpoint direction as horizontal coordinate and let $u$ be the unit
tangent. Then $\int_0^S(1-u_1)=\delta$. Remove the set where the uncentered maximal function of
$1-u_1$ exceeds a small fixed constant $c_0$. Its length is at most $C\delta$ by the weak maximal
inequality. Adjoin both endpoints to the retained set. Between retained times, and also between a
retained time and either endpoint, the horizontal gain is at least $(1-c_0)$ times elapsed arclength.
The endpoint pair satisfies the same estimate by the bound on $\delta$. Joining across removed
intervals by chords produces a graph $f$ of slope at most $1/2$ if $c_0$ is small. Its length does not
exceed $S$, so $E_I(f)\le C\delta$. Replacing arclength by horizontal projection on the retained part
costs at most $\delta\|X\|_\infty$ in the field integral. The discarded pieces and replacement chords
cost at most $C\delta\|X\|_\infty$. These comparisons follow by the change of variables for the
increasing horizontal coordinate after interpolation in the gaps. Using $e^v\ge1+v$, we obtain for an
absolute $c>0$
\begin{equation}\label{rough}
 \LL(P|_{\rm arc})\ge l+\delta/2+t\mathcal T_I(f)+c E_I(f).
\end{equation}

Uniformly over frames and these lengths we claim
\begin{equation}\label{rough2}
 \frac1l\sup_f\{-t(\mathcal T_I(f)-\mathcal T_I(0))-c E_I(f)\}
       \le C(t^{4/3}n+t\sqrt n)\le C/n ,
\end{equation}
where the graphs are pinned with slope at most $1/2$. Rescale both coordinates by $l$ and interpolate
on dyadic mesh $2^{-p}$ with $p=m+\lceil30\log_2 n\rceil$. The normalized field error is bounded by
$Cl2^{-p}2^m\sqrt n$ by the gradient bound and the energy does not increase. On a fixed frame the
expected supremum for the interpolants is bounded by $(ta_+)^{4/3}c^{-1/3}A_p$ using
Lemma~\ref{varcomp} and height scaling. The normalized variance of a difference of integrals divided
by $l$ is bounded by a constant, again by the strip estimate. Thus concentration costs $Ct\sqrt n$ on
a net of size $\exp(O(n))$. A net of mesh $2^{-4m}$ in origin, length and angle suffices, because the
same rescaled graphs can be used on nearby frames. The normalized energies agree and the normalized
integral discrepancy is bounded by $C L2^{-4m}2^m\sqrt n$. This proves \eqref{rough2}.

On the chord the quadratic remainder of the exponential is at most $C(tn)^2 l\le Cl/n$. Comparing this
upper bound for the chord cost with \eqref{rough}--\eqref{rough2} gives the result. For
$l<2^{-m}n^{-4}$ the arc lies in the ball of radius $2l$ about its start by the preliminary bound on
$\delta$. The gradient estimate makes the relative variation of the density there $O(t n^{-4}\sqrt
n)$, which suffices by comparison with the chord.
\end{proof}

\begin{proof}[Proof of part 1 of Proposition~\ref{singleT}]
It suffices to treat a minimizing arc with chord $l\ge L$. Its unit tangent $u$ satisfies \eqref{bmo}
on every subinterval with $M=C/\sqrt n$, since the squared mean oscillation equals one minus the
squared ratio of chord to length. Its average differs from the chord direction $e$ by $O(1/n)$. Thus
$\av |u-e|^4\le C/n^2$ and the relative length where $|u-e|>v$ is at most $C\exp(-cv\sqrt n)$.

Use maximal-function deletion again, this time removing points where the uncentered maximal function
of $|u-e|$ exceeds $\theta=C_3\log n/\sqrt n$. Apply the weak inequality to
$|u-e|\ind_{\{|u-e|>\theta/2\}}$ and take $C_3$ large. The removed fraction is at most $n^{-12}$. On
intervals joining retained points, including an endpoint, the mean tangent has distance at most
$\theta$ from $e$. This holds for the two endpoints as well. The interpolated graph has slope at most
$2\theta$, and in chord coordinates
\begin{equation}\label{clip4}
 \av_I |f'|^4\le C/n^2 .
\end{equation}
Indeed the retained part uses the tangent ratio with denominator at least $1-\theta$, and on each
filled gap use Jensen on the mean tangent or the small total removed length. The replacement at
bounded density loses at most $Cl n^{-12}$ for a lower bound.

For a polynomial list of deterministic frames, we have the following high probability bound for all
graphs with projection length $l'\in[L/2,40L]$, vanishing at their endpoints, and of slope at most
$3\theta$.
\begin{equation}\label{sharp}
 \frac{-t\mathcal T_{I'}(f)-E_{I'}(f)}{l'}\le b_m+C e_n .
\end{equation}
Here each frame specifies both endpoints. Use the interpolation in \eqref{rough2}. The mean upper
estimate for the supremum is $(ta_+)^{4/3}A_p\le b_m+C e_n$, with no reduction of the energy
coefficient. For concentration, the normalized variance of an individual integral is at most $C/l'$ by
finite range and integrability of the horizontal covariance. This costs $Ct\sqrt{\log n/l'}=O(e_n)$.
In these frames the normalized length of any such graph satisfying \eqref{clip4} is at least
\[
 1+\frac{t\mathcal T_{I'}(f)+E_{I'}(f)}{l'}
       -C\av_{I'} |f'|^4
       -Ct\big(\av_{I'}X(\cdot,f)^2\big)^{1/2}
                      \big(\av_{I'} |f'|^4\big)^{1/2}.
\]
This follows from $e^v\ge1+v$, the fourth-order lower bound on the square root and
$|\sqrt{1+z^2}-1|\le z^2/2$. The errors are $O(e_n)$ by Lemma~\ref{square}.

To use a polynomial list without evaluating the field at displaced graph points, extend the chord by
$n^{-5}$ at both ends and round the extended endpoints on a fixed mesh $n^{-20}$. Attach the two short
segments from the rounded points to the original endpoints. The new direction differs from the chord
direction by $O(n^{-20}/l)$ and the new short segments have relative slopes $O(n^{-15})$. Thus the
same spatial curve with these attachments is a graph of slope at most $3\theta$ in a listed frame. The
fourth moment bound persists since the slopes change by $O(n^{-20}/l)$ on the original part and the
projection Jacobian stays bounded. The attachments cost $O(n^{-5})$, negligible even before division
by $l$. All tests are in a fixed enlargement of the box. Combining the estimates proves part 1.
\end{proof}

\section{Composition with gaps between blocks}\label{paste}
Take consecutive active blocks satisfying \eqref{par}, each followed, except possibly the last one, by
\[
 g=\lceil80\log_2 n\rceil
\]
silent scale indices. The starting depth is zero. The field after the first block has the form
$X(x)+Y(bx)$ where $b=2^{m+g}$, and $Y$ has the normalized law of the remaining blocks independently
of $X$. For the last block take $Y=0$. Define the products
\[
 P_\pm=\prod_{\text{active blocks}}\big(1-b_m\pm C_* e_n\big)
\]
using the corresponding lengths $m$ and a sufficiently large constant $C_*$. Empty products are one.
We prove estimates uniform in the number of blocks. Put $\delta=n^{-4}$, and let $c_*=1/50$.

Call a site $z\in L\Z^2$ good for such a field if both of the following conditions hold.
\begin{enumerate}
\item Every path inside $z+[-10L,10L]^2$ with chord length $l\ge L$ has cost at least $lP_-$.
\item For every ordered segment in $z+[-4L,4L]^2$ of length $l\in[\delta L,3L]$, there is a path
between points within $\delta^3 L$ of the prescribed ends, at cost at most $lP_+$ for $l\ge L$ and
$2lP_+$ for $l<L$. In coordinates of the segment the path lies in
\begin{equation}\label{cone}
  -\delta^3 L\le x\le l+\delta^3 L,\qquad
  |y|\le c_*\min(|x|,|l-x|)+\delta^3 L .
\end{equation}
\end{enumerate}
The second requirement concerns the whole trace. Its narrowing near the ends is used only to connect
paths. These events are measurable. The first property follows by testing a countable dense set of
paths with chord distance greater than $L$ and taking limits, or using continuity of the internal
distance in the convex box. For the second, use a countable dense set of segments separately on each
length range. Existence with the closed bounds passes to limits by a positive lower bound for the
continuous density on the compact box, constant-speed parametrization and lower semicontinuity.
Equivalently the feasibility sets are closed in the uniform topology on positive densities for fixed
segments.

\begin{lemma}\label{good}
Every fixed site is good with probability at least $1-n^{-D_0}$, with $D_0=10^7$, for all large $n$ and all such sequences.
\end{lemma}
\begin{proof}
This is clear for no active blocks. Assume it for the fine field $Y$ and work at the origin for the
full field. Denote the products for $Y$ by $P_\pm'$. We use the following two events.
\begin{itemize}
\item The block estimates in Proposition~\ref{singleT}, with the segment net specified below, and the
field and gradient bounds hold, with failure at most $n^{-D_0}/3$.
\item Among fine sites in $[-15bL,15bL]^2$, every ball of radius $n^{45}$ contains fewer than $n$ bad sites for $Y$.
\end{itemize}
To check the second assertion, a violation gives $n$ sites within distance $2n^{45}$ of one of them.
At least $n/30^2$ lie in one residue class modulo $30L$ in both coordinates. Their good events use
disjoint white noises by the size of the defining boxes and the range of the fields. The failure
probability is at most
\[
 C b^2 (C n^{90})^n (n^{-D_0})^{n/900}=o(n^{-D_0}),
\]
since $\log b=O(n)$. In fine coordinates the coarse density is between $1/2$ and $2$ on our boxes. Its
relative variation within distance $n^{45}$ is at most
\begin{equation}\label{vary}
 C t 2^m\sqrt n\, n^{45}/b=O(n^{-30}).
\end{equation}

\paragraph{The lower bound.}
In fine coordinates stop an arbitrary path at successive first displacements $L$ from the preceding
stop, with one last remainder of displacement less than $L$. Assign each full piece to the nearest
site to its start. At a good site its fine cost is at least $L P_-'$. Retain its straight chord. At a
bad site jump to the end of the last full piece assigned to that site and skip the intervening pieces.
Such a jump has length at most $3L$, and no bad site is used twice. Append the final remainder chord.
The polygon lies in the box by convexity and has at least $b/3$ steps by its displacement.

Group consecutive steps into batches of between $n^5$ and $2n^5$ steps, absorbing a final incomplete
batch. Each batch has fewer than $n$ jumps by the second event and at most one remainder. Its added
Euclidean length is a fraction $O(n^{-4})$ of the retained good chord length. By \eqref{vary} and the
bounded density, after returning to the original coordinates the cost along the original path is at
least $P_-'(1-Cn^{-4})$ times the coarse cost of the polygon. The retained good pieces were disjoint
in path time. Part 1 of Proposition~\ref{singleT} proves the required bound.

\paragraph{Chains along clear segments.}
In fine coordinates suppose a straight segment of length $H\ge10L$ has only good sites within $6L$.
Subdivide it into equal lengths between $L$ and $2L$. Extend each portion by $4\delta L$ at both ends
and use the fine upper property at the site nearest its midpoint. At each joint use a transverse
segment of length $16\delta L$ centered there, using the upper property with its factor two if
necessary. The incident paths meet the transverse path. In the square of half-width $2\delta L$ about
the joint, \eqref{cone} ensures a left-right subcrossing of each longitudinal path and a top-bottom
subcrossing of the transverse path. Indeed within the longitudinal band of this square the transverse
errors are at most $6c_*\delta L+\delta^3L$ for the long paths and $10c_*\delta L+\delta^3L$ for the
short one. The endpoint constraints give the required overshoots. For completeness, rescale the
rectangle to $[0,1]^2$. If
$P(s)$ crosses from left to right and $Q(r)$ from bottom to top,
the continuous map $H(s,r)=(P_1(s)-Q_1(r),Q_2(r)-P_2(s))$
has its $i$th coordinate nonpositive on $x_i=0$ and nonnegative
on $x_i=1$, with $x=(s,r)$. Apply the Brouwer fixed point theorem
to $x\mapsto\operatorname{proj}_{[0,1]^2}(x-H(x))$, where projection
clips each coordinate to $[0,1]$. The signs force $H=0$ at a fixed point. Taking subarcs gives a
passage of fine cost at most $(1+C\delta)H P_+'$, within $L$ of the segment and with endpoints within
$6\delta L$ of its ends.

\paragraph{The upper bound.}
For any requested pair of length $l\ge L$, round both endpoints to a mesh $n^{-20}$. Apply part 2 of
Proposition~\ref{singleT} on this polynomial list, allowing lengths from $L/2$ to $4L$. For $l<L$ take
the prescribed straight line, whose coarse cost is at most $(1+Ctn)l$. The resulting graphs have slope
$o(1)$ in their own frames and every edge after scaling by $b$ has length at least $n^{80}$ for the
long case, and at least $b\delta L$ for the short case. Subdivide each edge so that the horizontal
spans are between $n^{30}$ and $2n^{30}$, which is possible for large $n$.

In the graph frame extend each resulting piece horizontally by $1000nL$ on each side, continuing its
line. Shift it vertically by at most $100nL$ so that only good sites lie within $6L$. This is possible
since the whole sweep lies in a ball of radius $n^{45}$, fewer than $n$ bad sites occur there and each
excludes a shift interval of length at most $13L$ for large $n$. At each joint similarly shift a
vertical segment by at most $100nL$ horizontally, with ends $500nL$ above and below the original
joint. All these tests are well inside the stated fine box. Use the clear segment construction on all
pieces. The passages on both incident pieces cross the vertical passage, by considering the rectangle
about the joint with half-width $200nL$ and half-height $250nL$. Both incident slopes have absolute
value below $1/10$ and each path stays within $L$ of its shifted segment. This gives the two
horizontal crossings and the vertical crossing, using the same subarc argument.

The total cost after rescaling back is at most
\[
 P_+'(1+C\delta+C nL/n^{30}+C n^{-30})
       \times\text{coarse cost of the initial polygon}.
\]
Indeed the strip changes, extensions and joint segments are local to a piece on the scale of
\eqref{vary}. Their extra Euclidean lengths are $O(nL)$ per piece. For the long segments this proves
the required cost by taking $C_*$ sufficiently large. For short segments the factor two is ample since
$tn=o(1)$. The entire constructed path is within $O(nL/b+n^{-20})$ of the prescribed graph and the
endpoints are achieved to this accuracy. Because the graph slopes are $o(1)$, its endpoints are within
$O(n^{-20})$ of the prescribed endpoints and $nL/b+n^{-20}=o(\delta^3L)$, \eqref{cone} holds for large
$n$. This completes the induction.
\end{proof}

\section{Recovering the original field}\label{restore}
Let $N=Jn$ for a positive integer $J$. Partition the $N$ bands into $J$ consecutive blocks of length
$n$. In the middle of each block place $r=\lfloor n/(4g)\rfloor$ consecutive disjoint slots of length
$g$ starting just after $\lfloor 3n/8\rfloor$ indices of that block. Thus the entire slot region fits
between positions $\lfloor 3n/8\rfloor$ and $\lfloor 5n/8\rfloor$ in each block. Delete one slot per
block. The retained runs then have lengths between $n/3$ and $2n$. We shall use two different choices
of amplitudes. Write $C(X)$ for the minimum cost of crossing the square $[-L/2,L/2]^2$ inside it in
density $e^{tX}$.

For every fixed deletion pattern and any amplitudes on the retained bands satisfying \eqref{par},
denote the resulting field by $\widetilde X$. By Lemma~\ref{good}, with probability at least
$1-n^{-D_0}$,
\begin{equation}\label{products}
 L P_-\le C(\widetilde X)\le 2L P_+.
\end{equation}
For the upper bound use the segment from $(-L,0)$ to $(L,0)$ and take a subarc crossing the square. As
$\sum m=J(n-g)$ and $g=O(\log n)$, we have uniformly
\begin{equation}\label{logs}
 \left|\log P_\pm+\kappa t^{4/3}N\log2\right|
   \le C N t^2\log n .
\end{equation}
In fact $b_m=O(n^{-1})$, $J+1\le 2J$ and $J t^{4/3} g=O(J e_n)$.

\paragraph{Upper estimate on the distance.}
Fix any one pattern and leave retained amplitudes equal to one. Conditional on the retained field, evaluation on a near-minimizing path gives
\[
 \E[C(X_N)\mid\widetilde X]\le
                 \exp(t^2Jg\log 2/2)\,C(\widetilde X).
\]
The omitted field is independent with constant variance $Jg\log2$. Measurable near minimizers may be
taken from a countable dense polygonal family, letting the slack go to zero. Markov's inequality and
\eqref{products} give, with probability bounded away from zero uniformly in $J$,
\[
 \log C(X_N)\le \log(8L)-\kappa t^{4/3}N\log2+C N t^2\log n .
\]
Let $J\to\infty$ at fixed $t$ and use Lemma~\ref{base}. This proves
$\lambda(t)\ge\kappa t^{4/3}-Ct^2\log n$.

\paragraph{Lower estimate on the distance.}
Independently of the field choose a uniform slot in each block, independently across blocks. In each
block multiply the $r-1$ surviving slots by $r/(r-1)$, leaving all indices outside the slots
unchanged. This is within the allowed range in \eqref{par} with fixed $C_0$ large enough. Let $\E_*$
denote averaging over the choices only.

For real $z_1,\ldots,z_r$ and a uniform index $U$, write $\bar z=r^{-1}\sum z_i$ and $Y=r(\bar z-z_U)/(r-1)$. Then
\begin{equation}\label{mgf}
 \log\E_* e^{vY}\le \frac{C v^2}{\log r}\sum_i z_i^2\qquad(v\in\R,\ r\ge2).
\end{equation}
For a proof set $B^2=4\sum z_i^2$. The $r$ possible values $y_i$ satisfy $\sum y_i^2\le B^2$. When $B>0$, convexity on $[0,1]$ gives
$\E_*\exp(Y^2\log r/B^2)\le 1+(r-1)/r\le2$.
For an independent copy $Y'$ Jensen gives $\E_*e^{vY}\le \E_*e^{v(Y-Y')}$. The difference is symmetric
and $\E_*\exp((Y-Y')^2\log r/(4B^2))\le2$ by Cauchy--Schwarz. Expand the hyperbolic cosine, using
$\E_*(Y-Y')^{2j}\le 2j!(4B^2/\log r)^j$ and $(2j)!\ge(j!)^2$, to get \eqref{mgf}. The zero case is
immediate.

Apply \eqref{mgf} at each point $x$ with $z_i$ the sum of the original field bands in slot $i$ of a
block. Its compensated change is exactly $Y$. By independence of the choices and Cauchy--Schwarz
within the slots,
\[
 \log\E_*\exp\big(t(\widetilde X(x)-X_N(x))\big)
 \le Ct^2\frac{g}{\log r}\sum_{i\le N}|Z_i(x)|^2.
\]
Here $g/\log r=O(1)$. Thus \eqref{point} gives an event of probability tending to one as $J\to\infty$
on which the right-hand side is bounded by $Ct^2N$ simultaneously in $x$. On this event, keeping the
full field fixed, evaluate each modified cost on the same full-field minimizing path. Integration of
the pointwise inequality yields
\begin{equation}\label{random}
 \E_* C(\widetilde X)\le e^{Ct^2N} C(X_N).
\end{equation}
The argument does not condition a Gaussian field on its own geodesic.

By averaging \eqref{products} over the patterns, with probability at least $1-2n^{-D_0}$ in the field,
at least half of the patterns satisfy its lower bound. The product $P_-$ may depend on the pattern but
\eqref{logs} is uniform. Thus, with probability bounded away from zero for large $J$,
\[
 \log C(X_N)\ge \log(L/2)-\kappa t^{4/3}N\log2-C N t^2\log n
\]
by \eqref{random}. Lemma~\ref{base} now gives $\lambda(t)\le\kappa t^{4/3}+Ct^2\log n$. This proves
\eqref{main1}. Since $d_\gamma\ge2$, the argument $t=\gamma/d_\gamma$
is at most $\gamma/2$. Thus $\lambda(t)=O(\gamma^{4/3})$,
and $d_\gamma=(2+\gamma^2/2)/(1-\lambda(t))=2+O(\gamma^{4/3})$. Substituting again gives
\eqref{main2}, completing the proof of Theorem~\ref{main}.

\section{A one-sided quadratic correction}\label{second}
We next retain terms that the comparison of Section~\ref{single} discards. We will prove the following stronger one-sided assertion.
\begin{theorem}\label{negative}
In the same normalization,
\begin{equation}\label{negative1}
 \limsup_{t\downarrow0}\frac{\lambda(t)-\kappa t^{4/3}}{t^2}\le -\frac12 .
\end{equation}
\end{theorem}

There are two competing scales in a block of $m$ bands. Put
\[
 \alpha=\kappa t^{4/3}\log2,\qquad b=\alpha m,\qquad v=t^2m\log2 .
\]
The term of size $b^2$ must be computed accurately even though the target error is $o(v)$. We will
recover $1-b+b^2/2+v/2$ as a lower bound, up to this error, on the renormalization factor for
distance. Taking logarithms cancels the $b^2/2$. The additional $v/2$ comes from spatial variance
along the curve. Replacing the field by its average along that curve would erase it.

Throughout Sections~\ref{second}--\ref{join2} change the block convention to
\begin{equation}\label{bigblock}
 \begin{gathered}
 n=\lceil t^{-2/3}\rceil,\qquad M=\lceil n(\log n)^3\rceil,\qquad
 M/3\le m\le 2M,\\
 1\le a_i\le a_+=1+C_0\log n/M,\qquad X=\sum_{i=1}^m a_i Z_i .
 \end{gathered}
\end{equation}
Here and through Section~\ref{full}, keep $L=n^4$ and the same
meaning of high probability. The normalized length of a graph $f$
on $I$ of length $l$ is
\[
  \LL(f)/l=\av_{x\in I} e^{tX(x,f(x))}\sqrt{1+f'(x)^2}.
\] We write $O_*(n^a)$ for a bound $C n^a(\log n)^C$ with a fixed constant, which can change from line
to line. This notation will only be used with power savings, or as an intermediate estimate. In
particular $O_*(n^{-2-c})=o(v)$ for any fixed $c>0$. Write $X_{i,j}$ as in Section~\ref{trace} with
$X_{i,i}=0$. Choose $C_0$ fixed and sufficiently large for the weights in Section~\ref{join2}.
Probability bounds are uniform for each deterministic choice of weights. They do not require a single
event for all real weight vectors. We use the slope scale $\rho=n^{-1/2}(\log n)^{10}$ below. All
statements concern fixed multiples of the box of side $L$, as enlarged when necessary.

\subsection{Projection estimates at two probability levels}\label{multi2}
On a long interval $I=[0,l]$, $L/2\le l\le 40L$, set $w=l/\lfloor l\rfloor$. Use the partition into
intervals of length $w2^{-i}$ for the averaging operator $\Pi_i$. Normalize $L^p$ norms by averaging
over $I$. We use any polynomial list of such frames and intervals. Write $F_{i,j}(x)=X_{i,j}(x,f(x))$,
$F_i=F_{i-1,i}$ and $F=F_{0,m}$.
With high probability, the following estimates hold simultaneously on all graphs of slope at most
$C_1\rho$ in the fixed enlarged boxes, for each fixed $C_1$.
\begin{align}
 \|\Pi_i F_{i,j}\|_2&\le C(1+\sqrt\rho\,(j-i)^{3/4}),&
 \|(1-\Pi_i)F_{h,i}\|_2&\le C, \label{projection}\\
 \|F_{i,j}\|_2&\le C\big(\sqrt{j-i}+\sqrt\rho\,(j-i)^{3/4}\big)
 \qquad (i<j). \label{reset}
\end{align}
The second estimate of \eqref{projection} holds also if the graph in an $i$-cell is replaced by its
chord, or if the oscillation of the coarse field on the union of both traces in that cell is used. The
root mean square of the averages of $X_{i,m}$ along these chords (horizontal measure) is at most $C$.

Here and below a bound on a root mean square over cells uses the cells' horizontal lengths as weights.
To prove the claims repeat the string estimates of Section~\ref{trace} on the entire interval. The
count is bounded by $Cn^C2^i 5^H$ with $H=\lfloor l\rfloor2^i$. Since $H\ge c n^4 2^i$, the
exponential bound there can use a constant times $H$ in place of $H\log n$. Dilation by $2^i$ leaves
cell widths in $[1,2]$. For chord averages take the absolute supremum over all affine graphs of slope
at most one and initial height in a prescribed unit interval after dilation. Its expected value is
bounded by a constant, uniformly in the number of bands. The increment variance is at most a constant
times the distance of the two affine parameter pairs by Lemma~\ref{varcomp}. Binary nets in the
bounded parameter rectangle therefore cost at most $C\sum_{j\ge0}2^{-j/2}\sqrt{1+j}$. The variance on
each line is bounded by the integrable covariance estimate. This gives the chord claim by the same
string proof. The recursion for \eqref{reset} is unchanged. These bounds apply also to the $L^2$ norm
of the maximum of $|F_{i,k}|$, $i\le k\le i+B$, with an extra $C\log(2B)$ factor on the right side of
\eqref{reset} for length $B$. Indeed decompose each prefix into at most one dyadic index interval of
each length. At each level bound a maximum by the square root of the sum of the squares. The same
proof handles suffixes.

We also need a local estimate with exponentially many tests. For a segment in the fixed enlarged boxes of length $0<l\le 100L$, let
\[
 j(l)=\min(m,\max(0,\lceil\log_2(1/l)\rceil)),\qquad k(l)=m-j(l).
\]
With high probability on every such segment and every graph $f$ of slope bounded by $\rho$ pinned to
the segment in its own frame, if $z_0$ is the initial endpoint, then
\begin{equation}\label{localF}
 \left(\av_I |X(\cdot,f)-X_{0,j(l)}(z_0)|^2\right)^{1/2}
       =O_*(\sqrt n).
\end{equation}
The earlier bands vary by $O(\sqrt m)$ by \eqref{point} and summation of the geometric series, unless
$j(l)=0$, when there are none. For the remaining bands dilate by $2^{j(l)}$ and cover by unit
intervals as in Section~\ref{trace}. For a list of $\exp(C_1m)$ tests, repeat the unit-interval proof
with a squared-excess threshold $C_2(2^i+m)$ at level $i$ of the rescaled field. It pays for all these
tests since the log string count is at most $C(2^i+m)$, allowing heights in a box of size $O(2^m L)$.
The two projection errors in the midpoint splitting argument now cost at most
\[
 C\big(1+\sqrt m\,2^{-i/2}+\sqrt\rho\,B^{3/4}\big)
\]
at a split index $i$ of a block of $B$ bands. For the earlier bands use
$\sum_{r\le i}2^{r-i}(1+\sqrt m\,2^{-r/2})\le C(1+\sqrt m\,2^{-i/2})$.
At the leaves the single-band bound is $C(1+\sqrt m\,2^{-r/2})$. In iterating the orthogonal
decomposition, errors at distinct nodes of the same generation enter in root sum of squares, by the
Euclidean triangle inequality. The extra terms cost at most $C\sqrt m$ per generation since split
indices are distinct. Summing over generations gives $O_*(\sqrt n)$, using also
$\sqrt{\rho}\,m^{3/4}=O_*(\sqrt n)$. A list of mesh $2^{-5m}$ in frame origins, angles and lengths
suffices by the gradient bound on the original field, transporting the same normalized graph. Use
separate nets in each range of $j(l)$, and use just the gradient estimate when $j(l)=m$. This proves
\eqref{localF}.

\subsection{The energy in a band of intermediate width}
For every fixed $\eta>0$, with high probability in the prescribed
long frames, all graphs of slope at most $C_1\rho$ satisfy
\begin{equation}\label{unitvar}
 \left|B^{-1/2}\|F_{i,i+B}\|_2-\sqrt{\log2}\right|\le\eta
\end{equation}
for $B$ a power of two in $[n^{19/20},2n^{19/20}]$ and $0\le i\le m-B$.
Here $C_1$ is any fixed constant. Both sides are needed because we
will also construct paths that need not minimize length.

\paragraph{First fix a width $D$ independent of $n$.}
Take $D$ a power of two and dilate by $2^i$ at the start of a $D$-band
block. The resulting smooth Gaussian field $Y$ has range two
and variance $(\log2)\sum_{k=i+1}^{i+D}a_k^2=D\log2+o(1)$.
There are $N=\lfloor l\rfloor 2^i$ consecutive cells of width $w\in[1,2]$.
Group them in runs of between $H_0=\lceil n^{1/8}\rceil$ and $2H_0$
cells, absorbing any final short run.
Round the initial height of the graph in each run down to mesh
$r_n=n^{-1/8}$. Since $4H_0 C_1\rho=o(r_n)$, the graph stays within
$2r_n$ of the recorded height throughout that run.
The number of strings of recorded heights is at most
$C n^C 2^i 5^{N/H_0+1}$, including the first choice.

For a fixed string and cell $C$ whose run has recorded height $y_C$ set
\[
 Z_C^+=\av_{x\in C}\sup_{|y-y_C|\le2r_n}Y(x,y)^2,\qquad
 Z_C^-=\av_{x\in C}\inf_{|y-y_C|\le2r_n}Y(x,y)^2 .
\]
These two variables bound the graph average in this cell for
\emph{every} graph with that string. Their expectations are
$D\log2+o(1)$ uniformly. Indeed the difference from the horizontal
line average is bounded by $4r_n\sup |Y\partial_yY|$ in the box.
The fixed-width fields and their derivatives have bounded expected
suprema and Gaussian tails there by the grid argument in
Lemma~\ref{base}, with constants depending on $D$. In particular
$\E\exp(c_D Z_C^\pm)\le C_D$ for some $c_D>0$.
For $|s|\le c_D/2$, Taylor's formula then gives
$\E\exp(s(Z_C^\pm-\E Z_C^\pm))\le\exp(C_D' s^2)$.
Cells in each residue class modulo five use disjoint noises. Applying
the exponential bound in the five classes, for each fixed $\delta>0$
the failure probability for either mean over the $N$ cells to lie
within $\delta$ of $D\log2$ is at most $C\exp(-c_{D,\delta}N)$.
The log string count is $o(N)$ uniformly since $N\ge c n^4 2^i$.
The union bound covers all strings, starting indices and frames.
This proves two-sided control for each fixed width without conditioning
the field on a random curve.

\paragraph{Now merge equal adjacent blocks.}
For adjacent halves $U,V$ of a trace block, with $U$ the coarser one,
project at their common index $i$. Orthogonality and the triangle
inequality yield
\[
 \left|\|U+V\|_2-(\|U\|_2^2+\|V\|_2^2)^{1/2}\right|
 \le 2\big(\|(1-\Pi_i)U\|_2+\|\Pi_i V\|_2\big).
\]
If each half has width $h$, the normalized error after dividing by
$\sqrt{2h}$ is at most $C(h^{-1/2}+\sqrt{\rho}\,h^{1/4})$
by \eqref{projection}. The root mean square of two numbers in an
interval of nonnegative numbers belongs to the same interval.
Thus the errors from $D,2D,\ldots,B/2$ add to at most
$C/\sqrt D+C\sqrt{\rho}\, B^{1/4}$. Choose $D$ large, then the
fixed-width tolerance small, then $n$ large. The second term tends
to zero since $-1/4+19/80=-1/80$. This gives \eqref{unitvar}.

\section{Two local laws on minimizing arcs}\label{twolaws}
Take endpoints in $[-11L,11L]^2$ and minimize cost inside $[-100L,100L]^2$. Comparison with the chord and $t\|X\|_\infty=o(1)$ bound their
Euclidean lengths by $(1+o(1))22\sqrt{2}L<32L$. They stay inside
$[-50L,50L]^2$, and the subarc competitors with slopes at most
$\rho$ in chord coordinates stay inside the larger box. On each nontrivial subarc let $S$ be its
Euclidean length, $l$ its chord length, and $\overline X_{\rm ch}$ the average of $X$ on the chord.

\begin{lemma}\label{arc2}
With high probability the following hold simultaneously on all these subarcs.
\begin{align}
 \frac Sl-1&=\frac{\alpha k(l)}3+O_*(n^{-11/10}),\label{chordenergy}\\
 \frac t l\int_{\rm arc} X\,ds-t\overline X_{\rm ch}
    &=-\frac{4\alpha k(l)}3+O_*(n^{-11/10}).\label{chordmean}
\end{align}
Here $ds$ is Euclidean arclength.
\end{lemma}
\begin{proof}
We first have $S/l-1\le C(t^{4/3}m+t\sqrt m+t^2m^2)=O_*(n^{-1})$. Indeed the proof of Lemma~\ref{arc}
applies with $m$ in place of $n$ in the field, entropy and concentration estimates, keeping $t$
unchanged. Apply the maximal-function construction leading to \eqref{clip4} locally on each subarc
with the John--Nirenberg scale $O(n^{-1/2}(\log n)^3)$. We may take a pinned graph of slope at most
$\rho/2$ replacing at most a fraction $n^{-100}$ of the arc, by joining the gap endpoints by straight
lines of no greater length. For $l<2^{-m} n^{-4}$ the gradient bound and comparison to a chord give
\eqref{chordenergy}--\eqref{chordmean} directly.

For $l\ge 2^{-m}n^{-4}$ use the linear objective
\[
 H_\theta(f)=-\frac{t}{l}\big(\mathcal T_I(f)-\mathcal T_I(0)\big)
             -\frac{\theta}{l}E_I(f).
\]
For each $\theta\in\{1,1\pm n^{-1/10}\}$ we claim, uniformly over these frames,
\begin{equation}\label{action2}
 \sup_{\Lip(f)\le\rho} H_\theta(f)
 \le \theta^{-1/3}\alpha k(l)+O_*(n^{-5/4}),\qquad
 \sup_{\Lip(f)\le\rho} H_1(f)
 \ge \alpha k(l)-O_*(n^{-5/4}).
\end{equation}
Only pinned graphs are used. For the upper bound apply the upper strip comparison on the normalized
interval, interpolating at depth $p=k(l)+\lceil40\log_2 n\rceil$. The interpolation error of the field
average is bounded by $C l2^{-p}2^m\sqrt m$ on \eqref{point}, and the energy decreases. The mean bound
for the interpolants is $(ta_+)^{4/3}\theta^{-1/3}A_p$.

For the lower bound on a fixed segment of length at most one, discard the bands through $j(l)$ for the
expectation lower bound by independence and Jensen. If $k=k(l)\le 50\log_2 n$ use zero. Otherwise
dilate by $2^{j(l)}$ and apply the proof of Lemma~\ref{comparison} to the $k$ remaining bands on an
interval of length in $[1,2]$, using $p'=k-\lceil20\log_2 n\rceil$ and slope bound $C
t^{2/3}\sqrt{p'\log p'}\le\rho/2$. In that proof the error is bounded by
\[
 C\left[t^{4/3}\big(1+k-p'+k(\rho^2+a_+-1)\big)
       +t^2(k+1)+t\sqrt{2^{-k}p'2^{p'}}\right]=O_*(n^{-2}).
\]
Subtracting the chord integral does not change the mean. For $l>1$ partition into equal pieces of
lengths in $[1,2]$ and use the product argument of Proposition~\ref{singleT}. The graphs in the lower
comparison stay in the larger box.

In both directions the centered Gaussian variables in $H_\theta$ have standard deviations at most
$Ct\sqrt\rho$ by the upper strip bound. Thus concentration over $\exp(O(m))$ tests costs only
$O(t\sqrt{\rho m})=O_*(n^{-5/4})$. As in \eqref{localF} use a $2^{-5m}$ net with $j(l)$ fixed,
transporting normalized graph labels. This proves \eqref{action2}.

Subtract the constant $X_{0,j(l)}(z_0)$ from the field before comparing lengths. This multiplies every
cost by the same positive factor. By \eqref{localF} the Taylor error after retaining the linear field
integral and quadratic slope energy is $O_*(n^{-2})$ per unit length, uniformly on the pinned graphs.
Indeed the three error bounds are $O(\rho^4)$, $O_*(t^2n)$ and $O_*(t\rho^2\sqrt n)$. Put $f$ equal to
the clipped minimizing arc. Its loss from the replacements is negligible. Therefore $H_1(f)=\alpha
k(l)+O_*(n^{-5/4})$. Subtract the two bounds for the perturbed penalties from this identity, using
$H_\theta(f)-H_1(f)=(1-\theta)E_I(f)/l$.
With $e=n^{-1/10}$ and $A=\alpha k(l)$ this gives
\[
 \frac{A[1-(1+e)^{-1/3}]}e-O_*(n^{-5/4}/e)
 \le \frac{E_I(f)}l\le
 \frac{A[(1-e)^{-1/3}-1]}e+O_*(n^{-5/4}/e).
\]
Taylor's formula for $\theta^{-1/3}$ gives
\[
 \frac{E_I(f)}l=\frac{\alpha k(l)}3+
 O_*(n^{-1}n^{-1/10}+n^{-5/4}n^{1/10}).
\]
The graph length excess differs from this by $O(\rho^4)$. Replacing its horizontal integral by an
arclength integral costs at most $Ct\|X\|_\infty\rho^2=O_*(n^{-3/2})$ after multiplication by $t/l$.
Undoing the negligible deletions gives both formulas.
\end{proof}

Fix a long chord from the list of Section~\ref{multi2}. For the rest of the block proof take the
single graph $f$ obtained by clipping the entire minimizer as in the preceding proof. Let $\mathcal
B\subset I$ be the horizontal projections of the replaced intervals in the interpolated
parametrization. They are disjoint up to endpoints and $|\mathcal B|/l\le Cn^{-100}$. Write
\[
 S=f',\quad S_j=\Pi_j S,\quad
 u_j=\frac23\alpha(m-j)_+,\quad b_j=\alpha\min(j,m),\qquad
 q=\lceil 40\log_2 n\rceil .
\]
Here $S$ from now on denotes slope. Let $P=m+q$. Define a measure $\nu$ on $I$ by pushing the removed
arclength forward under the interpolated horizontal parametrization. Its mass is at most $Cn^{-100}l$
and it dominates Lebesgue measure on $\mathcal B$, since horizontal speed in the interpolation is at
most one. For an interval $J\subset I$ set $\varepsilon_J=\nu(J)/|J|$. If $|J|$ is within fixed
constant factors of $2^{-j}$, or between $1$ and $l$ for $j=0$, then
\begin{equation}\label{localS2}
 \left|\av_J (S-\av_J S)^2-u_j\right|
       \le O_*(n^{-11/10})+C\rho^2\min(1,\varepsilon_J).
\end{equation}
If $\varepsilon_J<1/2$, trim both ends of $J$ to retained points, losing relative length at most
$\varepsilon_J$. Each complete removed interval of the graph represents an original subarc. Its
arclength excess over its chord is at most $O_*(n^{-1})$ times its arclength by the rough bound in
Lemma~\ref{arc2}, hence at most $C\rho^2$ times that arclength. On the trimmed graph Taylor expansion
of the square root converts the graph excess over its chord, divided by projection length, into half
its slope variance up to $O(\rho^4)$. The trimmed chord length is comparable to $|J|$ if
$\varepsilon_J<1/2$. Thus $k$ at this chord differs from $(m-j)_+$ by $O(\log n)$ at most. Restoring
the trimmed ends costs $C\rho^2\varepsilon_J$ in the variance. If $\varepsilon_J\ge1/2$ use the slope
cap. This proves \eqref{localS2}.

We use the following integrated version of the field estimate instead of moving any fine field values. For $0\le i\le m$,
\begin{equation}\label{localF2}
 \|t\Pi_i F_{i,m}+2u_i\|_2=O_*(n^{-11/10}).
\end{equation}
On each $i$-cell $J$ with $\varepsilon_J\le n^{-10}$ apply \eqref{chordmean} to the trimmed endpoints above.
The original length removed from the sides and from the completed
gaps is at most $\nu(J)$, by the definition of the pushforward.
The trimmed chord length divided by $|J|$ is $1+O(\rho^2+n^{-10})$.
For its fine-field average use the chord estimate in \eqref{projection},
as detailed below. The omitted and trimmed terms cost at most $Ct\|X\|_\infty n^{-10}$, the change
from arclength to horizontal measure costs $O_*(n^{-3/2})$, and $k$ changes by $O(1)$. Keep the
trimmed chord itself. The first $i$ bands on it differ from their values on the original graph by at
most the oscillation on a window of size $C2^{-i}$ about the cell. The root mean square of these
oscillations is bounded by $C$ by the gradient string estimate in \eqref{projection}. The average of
the remaining bands on the trimmed chord also has root mean square at most $C$, since it extends to an
affine graph across the cell of slope at most $\rho$ and the additional parts have relative length at
most $n^{-10}$. The cells with $\varepsilon_J>n^{-10}$ have total relative length at most $Cn^{-90}$
and are harmless by \eqref{point}. This proves \eqref{localF2}. In particular the chord averages on
the entire collection of unit-size cells have bounded root mean square even for field-dependent
endpoints.

\section{Spatial averages for two classes of paths}\label{mart}
We give a common argument for clipped minimizing paths and for the
competitors constructed in Section~\ref{full}. In this section averages,
projections and norms are taken in the probability measure $dx/l$ on a
long interval $I$. Let $S=f'$, $S_i=\Pi_i S$, $P=m+q$ as in
Section~\ref{twolaws}, and put $\sigma=1.095$. Write
$b_i=\alpha\min(i,m)$, $u_i=2(b-b_i)/3$.
We use the following hypotheses on a graph in a prescribed frame.

\begin{enumerate}
\item The slope is bounded by $C\rho$ and $\|S_0\|_2^2=O_*(n^{-\sigma})$.
There is a nonnegative measure $\nu$ of mass at most $C n^{-90}l$
on $I$. With $\varepsilon_J=\nu(J)/|J|$, each level $i$ cell $J$,
$0\le i\le P$, satisfies
\[
 \left|\av_J(S-\av_J S)^2-u_i\right|
 \le O_*(n^{-\sigma})+C\rho^2\min(1,\varepsilon_J).
\]
Use disjoint cells, assigning endpoints consistently. In particular
\begin{equation}\label{squares}
 \|\Pi_i[(S-S_i)^2]-u_i\|_2=O_*(n^{-\sigma}),
\end{equation}
since $\sum_J |J|\min(1,\varepsilon_J)^2/l\le\nu(I)/l$.
\item For $0\le i\le m$, the horizontal field averages satisfy
\begin{align}
 \av_I tF_{0,i}&=-4b_i/3+O_*(n^{-\sigma}),\label{mean2}\\
 \|t\Pi_i F_{i,m}+2u_i\|_2&=O_*(n^{-1.0475}).\label{tailcommon}
\end{align}
We also use \eqref{projection}, in particular
\begin{equation}\label{osc2}
 \|t(F_{0,i}-\Pi_i F_{0,i})\|_2\le Ct .
\end{equation}
\end{enumerate}

For the clipped minimizers the first hypothesis follows from
\eqref{localS2}. In fact $\av_I S=0$, so subtracting the averaged
level zero variance from the variance on $I$ gives the bound on
$\|S_0\|_2^2$. Equation \eqref{localF2} gives \eqref{tailcommon}
with exponent $1.1$ and taking averages at $0,i$ gives \eqref{mean2}.
We allow the weaker exponents above to include the second class.

\begin{lemma}\label{three}
With high probability, uniformly for graphs satisfying these hypotheses
with fixed constants and logarithmic powers,
\begin{align}
 \av_I S^4&=\tfrac43 b^2+o(v),\label{four2}\\
 \sum_{i=1}^m \av_I t F_i(S^2-S_{i+q}^2)&=-\tfrac49 b^2+o(v),\label{cross2}\\
 \av_I (tF)^2&=\tfrac{16}9 b^2+v+o(v).\label{var2}
\end{align}
In \eqref{var2}, an $o(v)$ assertion with high probability means that
for every fixed $\eta>0$ the absolute error is at most $\eta v$ with
high probability for all sufficiently large $n$.
\end{lemma}
\begin{proof}
\textbf{Step 1. Bound the sum of squared slope increments in groups.}
Write $d_j=S_j-S_{j-1}$ for $1\le j\le P$. These are martingale
differences under $dx/l$, with equal-weight binary splits. Partition
the indices into groups $(a,c]$ of size $B$ as in \eqref{unitvar}
and a possibly shorter final group. Their number is $O_*(n^{0.05})$.
For $A_{ac}=\sum_{a<j\le c}d_j^2$, conditional orthogonality gives
\[
 \Pi_a A_{ac}=\Pi_a[(S-S_a)^2]-\Pi_a[(S-S_c)^2].
\]
Consequently \eqref{squares} implies
\begin{equation}\label{cond2}
 \|\Pi_a A_{ac}-(u_a-u_c)\|_2=O_*(n^{-\sigma}).
\end{equation}
The same identity holds starting at any index in the group.
On each starting cell $J$ with $\varepsilon_J\le n^{-10}$, the
weighted average of descendant mass ratios is at most $n^{-10}$.
Thus the conditional expectation of the remaining sum of squares is
$O_*(Bn^{-2}+n^{-\sigma})=O_*(n^{-1.05})$. On the other cells it is
at most $C\rho^2$, and these cells have relative measure $O(n^{-80})$
per level. For one step, $d_j^2$ is constant on its parent by symmetry
and is $O_*(n^{-\sigma})$ on the good parents. Since
$\sum_j\av_I d_j^2\le C\rho^2$, we obtain
\begin{align}
 \sum_j\av_I d_j^4&=O_*(n^{-1-\sigma}),\nonumber\\
 \sum_{(a,c]}\|A_{ac}\|_2^2
 &=\sum_j\av_I d_j^4+
 2\sum_{(a,c]}\sum_{a<j<c}\av_I d_j^2\,\Pi_j\left(\sum_{k=j+1}^c d_k^2\right)
 =O_*(n^{-2.05}).\label{squarefun}
\end{align}
The last estimate uses the remaining-sum bound at $j$ and the
pointwise bound $|d_j|\le C\rho$ on exceptional cells.

\paragraph{Step 2. Compute the fourth moment.}
Set $M_{ac}=\max_{a\le j\le c}|S_j-S_a|$. By the martingale maximal
inequality,
$\sum_{(a,c]}\|M_{ac}\|_2^2\le4\sum_{(a,c]}\|S_c-S_a\|_2^2\le C\rho^2$.
Indeed stopping at the first crossing of $r$ gives
$r\PP_I(M_{ac}>r)\le\av_I |S_c-S_a|\ind_{\{M_{ac}>r\}}$
where $\PP_I$ denotes $dx/l$. Integrate in $r$ and use Cauchy--Schwarz.
It follows from \eqref{squarefun} that
\[
 \left|\sum_j\av_I S_{j-1}^2d_j^2-\sum_{(a,c]}\av_I S_a^2 A_{ac}\right|
 \le C\rho\Big(\sum\|M_{ac}\|_2^2\sum\|A_{ac}\|_2^2\Big)^{1/2}
 =O_*(n^{-2.025}).
\]
Since $\av_I S_a^2=u_0-u_a+O_*(n^{-\sigma})$, \eqref{cond2} and
$\|S_a\|_\infty\le C\rho$ yield
\[
 \sum_j\av_I S_{j-1}^2d_j^2
 =\sum_{(a,c]}(u_0-u_a)(u_a-u_c)+o(v)=u_0^2/2+o(v).
\]
The summed conditional error is $O_*(n^{0.05-1-\sigma})$.
The mesh error is at most $C u_0\max(u_a-u_c)=O_*(n^{-2.05})$.
Expanding $S_j^4-S_{j-1}^4$ and averaging cancels both odd terms.
The remaining terms are $6S_{j-1}^2d_j^2+d_j^4$. The initial
fourth moment is at most $C\rho^2\|S_0\|_2^2$, and replacing $S_P$
by $S$ costs at most $C\rho^2\av_I(S-S_P)^2$ by conditional centering.
Both are $o(v)$. Hence $\av_I S^4=3u_0^2+o(v)$, giving \eqref{four2}.

\paragraph{Step 3. Retain the correlation between field and slope.}
In \eqref{cross2} replace $S^2$ by $S_P^2$. For the linear error
$2S_P(S-S_P)$ subtract $\Pi_P F$ from $F$, at oscillation cost
$O(2^{-q}\sqrt m)$ by \eqref{point}. The other error is at most
$\|tF\|_2\,C\rho\|S-S_P\|_2=O_*(n^{-2.0475})$ by \eqref{reset}
and \eqref{squares}.
Telescoping $S_P^2-S_{i+q}^2$ gives $2S_{j-1}d_j+d_j^2$ for $j>i+q$.
For the first term subtract $\Pi_{j-1}F_i$, with oscillation at most
$C2^{-q}\sqrt m$. Even summed over $mP$ pairs this error is $o(v)$.
The remaining expression is
\[
 \sum_{j=1}^P\av_I d_j^2\,t F_{0,(j-q-1)_+}.
\]
Within $(a,c]$ replace the field factor by $tF_{0,a\wedge m}$.
By the maximal version of \eqref{reset} on at most $B+q+1$ bands
the maximum change has $L^2$ norm $O_*(t\sqrt B)$.
Use \eqref{squarefun} and Cauchy--Schwarz over groups. The total
cost is $O_*(n^{-1.025} n^{0.025}t\sqrt B)=O_*(n^{-2.025})$.
Projection of this factor by $\Pi_a$ costs $O_*(tn^{-1})$ by
\eqref{osc2} and the same argument.
By \eqref{cond2}, \eqref{mean2} and $\|t F_{0,a\wedge m}\|_2=O_*(n^{-1})$,
the resulting sum equals
\[
 -\tfrac43 \sum_{(a,c]} b_a (u_a-u_c)+o(v)=-\tfrac49 b^2+o(v).
\]
Indeed $u_a-u_c=2(b_c-b_a)/3$, the mesh error is $O(b\alpha B)$
and the summed conditional error is $O_*(n^{0.05-\sigma-1})$.

\paragraph{Step 4. Compute the spatial variance.}
Take the complete groups $(a,c]$ ending at $c\le m$.
The projection $\Pi_c-\Pi_a$ preserves $F_{a,c}$ up to an $L^2$
error $O(1+\sqrt\rho B^{3/4})$ by \eqref{projection}.
Its action on $F_{0,a}$ costs at most $C$. Its action on $F_{c,m}$
has norm at most $O_*(n^{1.5-1.0475})$ by \eqref{tailcommon} at $c$,
since constants vanish. Both $n^{0.4525}$ times any fixed log power
and $1+\sqrt\rho B^{3/4}$ are $o(\sqrt B)$.
By \eqref{unitvar} each squared projection norm of $F$ is
$(\log2+o(1))B$ with the fixed-tolerance convention of the statement.
Set $k=B\lfloor m/B\rfloor$. The last projection satisfies
\[
 \|(1-\Pi_k)F\|_2\le C+\|F_{k,m}\|_2=O(\sqrt B)
\]
by \eqref{projection}--\eqref{reset}. Its square contributes
$O(t^2 B)=o(v)$. At level zero,
$\|t\Pi_0F+2u_0\|_2=O_*(n^{-1.0475})$, so
$\|t\Pi_0 F\|_2^2=16b^2/9+o(v)$. All these projections are orthogonal.
The complete groups contribute $t^2(k\log 2+o(m))=v+o(v)$.
This proves \eqref{var2}.
\end{proof}

\section{Taking the norm of the smoothed tangent}\label{rad}
We now specify the kernel of Section~\ref{strips}. Use $K(z)=c\exp(-1/(1-|z|^2))$ on the open unit
disk and zero elsewhere, with the constant fixing its $L^2$ norm. Its derivatives of each fixed order
are bounded by $C_\delta K^{1-\delta}$ for every $0<\delta<1$. In a long frame write
\[
 U_f(y,r)=\int_I r^{-1}K(((x,f(x))-y)/r)\,dx,\qquad
 V_f(y,r)=\int_I r^{-1}K(((x,f(x))-y)/r) f'(x)\,dx.
\]
Let $a(r)=a_i$ on the $i$th band and zero elsewhere. In the coordinates of each frame use the same
scalar noise as in $X$ (pulled back by the frame isometry). Set
\[
 T^\circ(f)=\int a(r)\sqrt{U_f^2+V_f^2}\,W(dy,dr).
\]
The integral is first defined for each deterministic graph. The simultaneous version used on random graphs is described below.

\begin{lemma}\label{norm}
With high probability in the prescribed long frames,
\begin{align}
 \sup_{f}\frac{-t T^\circ(f)-E_I(f)}{l}&\le b+o(v),\label{rotscore}\\
 \frac{tT^\circ(f)}l
 &=\sum_{i=1}^m \av_I t F_i\big(1+\tfrac12 S_{i+q}^2\big)+o(v).
 \label{rotcomp}
\end{align}
The supremum is over pinned graphs of slope at most $\rho$. The second formula holds for the clipped minimizers of Section~\ref{twolaws}.
\end{lemma}
\begin{proof}
The norm map is a contraction. If $H$ denotes the oriented strip between two graphs with the same
endpoints, their $U$ and $V$ differences are, up to signs, the convolution of $\partial_y H$ and
$\partial_x H$ with the scale kernel (here the derivatives are in the two spatial directions). This
follows by integration by parts, the endpoint terms cancelling. The two Fourier multipliers over all
radii now sum to $2\pi$, by the calculation in Lemma~\ref{varcomp}. Thus
\begin{equation}\label{curl}
 \E |T^\circ(f)-T^\circ(g)|^2\le 2\pi a_+^2\|f-g\|_1 .
\end{equation}
An individual variance is at most $Cl$ since $|V_f|\le\rho U_f$ and the scalar line covariance is
integrable. Interpolate on the full interval at depth $p=m+\lceil80\log_2 n\rceil$. The interpolant
supremum in \eqref{rotscore} has expectation at most $(ta_+)^{4/3} A_p$ by comparison and
concentration scale $Ct/\sqrt l$. These give $b+o(v)$ with high probability since $O(t^{4/3}\log
n)=o(v)$. We justify the extension to all graphs together with the second claim.

\paragraph{Local action of white noise.}
On the $i$th band put $R=2^{-i}$ and use units of $R$ in both spatial coordinates and the radius. The
control measure becomes $R^2\,dy\,dr/r$ in these coordinates. Partition the horizontal coordinate of
the noise into cells of width $w R$ extending the level $i$ grid to the whole line. Only $O(1)$ extra
cells beyond either end matter. In each cell the kernel uses a horizontal interval $J$ obtained by
enlarging the cell by $2R$ on both sides and intersecting with $I$. Empty intersections can be
ignored. To avoid very short intervals, enlarge $J$ further inside $I$ to a union of consecutive level
$i$ cells of length between $wR$ and $9wR$ (or all available cells if fewer). This does not change the
support statement. Choose a vertical window of fixed rescaled size containing all contributions, using
an integer rounding of the height at a point of $J$. These windows can be indexed by height strings as
in Section~\ref{multi2}.

On a rescaled box of this form there is a nonnegative random variable $Z$ of uniformly bounded
Gaussian upper tail such that, simultaneously for every $C^2$ integrand $\phi$ on the box,
\begin{equation}\label{smooth}
 \left|\int_{\rm box}\phi\,dW\right|\le C R Z\,\|\phi\|_{C^2}
\end{equation}
in the original noise normalization. Here $C^2$ uses the maximum of
the sup norms of derivatives of orders zero through two, and $H^2$
uses the square root of the sum of their squared $L^2$ norms.
To see this, use a bounded extension of $H^2$ on a rectangular box to a slightly larger torus (extend
from $s\ge0$ across each face by $3\phi(-s)-2\phi(-2s)$ for $s<0$ near the face, then use a smooth
cutoff). Pair the Fourier series of the extension against the noise restricted to the box. The squared
negative norm of the normalized noise is a sum of squared Fourier coefficients with weights
$(1+|k|^2)^{-2}$, summable in dimension three. Its mean is bounded and it has a finite exponential
moment at a fixed small coefficient by Jensen with normalized weights and the uniform Gaussian
variance bound. The density $1/r$ is bounded on the rescaled radius interval. This proves
\eqref{smooth} by Cauchy--Schwarz and gives a simultaneous linear realization consistent with each
deterministic integral. For fixed choices the boxes at different horizontal cells have disjoint noise
interiors. As in \eqref{projection}, with high probability,
\begin{equation}\label{znorm}
 \frac1l\sum_{\rm cells} R Z^2\le C
\end{equation}
on each band for every allowed string. One may construct the realization on a countable family of
boxes, using a common version on overlaps by equality on a countable dense test set. Equivalently take
the continuous extension from a countable dense family of graphs by the stability estimates below.

\paragraph{Stability at the cutoff.}
In a cell, in the rescaled coordinates, $U_f,V_f$ are integrals of $r^{-1}K$ against $dx,f'(x)dx$ on a
bounded interval. All partial derivatives through order two in the noise coordinates are bounded by
$C_\delta U_f^{1-\delta}$, by the kernel bound and H\"older. This also holds if $f'$ in $V$ is
replaced by a measurable function of absolute value at most one. Thus the norm of $(U_f,V_f)$ has
bounded $C^2$ norm, even across zeros, by the derivative formulas for the Euclidean norm. More
explicitly, for two such vectors differing by $h\le1$ in $C^2$, their norms differ in $C^2$ by at most
$C h^{1/3}$. Where either $U$ is below $\sqrt h$, both are $O(\sqrt h)$ and the second derivatives of
the norms are $O(h^{(1-2\delta)/2})$. Elsewhere the derivative of the norm has variation $O(h/U)$, and
the Hessian variation is $O(h/U^2)$, with $U$ the smaller first component. Multiplication by the
kernel derivative bounds gives the claim for $\delta$ small. At zeros these same derivative estimates
extend by continuity, or by first regularizing the norm with an additional constant component and then
taking the uniform limit.

Two graphs with equal endpoints and rescaled sup distance $\epsilon$ give $C^2$ differences at most
$C\epsilon$ in $U,V$. For $V$ integrate the derivative difference by parts against the kernel along
one graph. This argument uses the whole horizontal interval with the kernel vanishing outside its
support. Thus the simultaneous realization is continuous in the uniform graph norm on the
slope-bounded family. The mesh used for \eqref{rotscore} gives $\epsilon\le C L n^{-80}$ on every
band. By \eqref{smooth}--\eqref{znorm} its cumulative error is negligible after dividing by $l$, and
energy decreases under interpolation. This proves \eqref{rotscore}.

\paragraph{A second-order comparison.}
Write $s_i=S_{i+q}$ and replace $f'$ in $V_f$ by $s_i$ while keeping the graph itself. Call the
resulting kernel $V_i$. The $C^2$ error is $O(2^{-q})$ by integrating by parts with the primitive of
$f'-s_i$ of rescaled sup norm at most $C2^{-q}$. Thus the corresponding norm change is $O(2^{-q/3})$
in $C^2$. Let $K_f$ denote the integrand defining $U_f$ in these units. We compare the modified norm
with $U_f+\frac12\int K_f s_i^2\,dx$. For each cell put
\[
 D_J=\av_J|s_i-\av_J s_i|^2 .
\]
For every fixed $0<\epsilon<1$ the $C^2$ error is bounded by
\begin{equation}\label{quadr}
 C_\epsilon\big(\rho^4+D_J^{1-\epsilon}\big).
\end{equation}
Indeed, expanding the norm through its quadratic term gives $U_f+V_i^2/(2U_f)$ with $C^2$ error
$O(\rho^4)$, since $|V_i|\le\rho U_f$ and derivatives of $V_i$ cost $C_\delta\rho U_f^{1-\delta}$.
Twice the remaining discrepancy in absolute value is
\[
 \int K_f(s_i-c)^2\,dx-
       \frac{(\int K_f(s_i-c)\,dx)^2}{U_f},\qquad c=\av_J s_i ,
\]
with continuous extension by zero. The first term costs $C D_J$ in $C^2$. The integral in the
numerator before squaring, along with its first two derivatives, is bounded both by $C_\delta
U_f^{1-\delta}$ and by $C_\delta \sqrt{D_J}\,U_f^{1/2-\delta}$, the latter by Cauchy--Schwarz.
Differentiating the quotient at most twice therefore bounds it and its derivatives by
$C_\delta\min(U_f^{1-4\delta},D_J U_f^{-4\delta})$. Take $4\delta<\epsilon$. This gives \eqref{quadr}.

We control the cumulative error using the following two deterministic bounds.
\begin{equation}\label{oscS}
 \sum_{i=1}^m\frac1l\sum_{\rm cells}R D_J=O_*(n^{-1}),\qquad
 D_J\le O_*(n^{-11/10})+C\rho^2\min(1,\varepsilon_J).
\end{equation}
For the second, subtract the average of the residual variances on the $(i+q)$-cells of $J$ from the
variance on $J$ and apply \eqref{localS2}. This is legitimate since $J$ is their union and
$u_i-u_{i+q}\le C\alpha q$.

For the first bound extend $S_j$ and the differences $d_j$ by zero outside $I$, with $d_0=S_0$. For
$|h|\le 20R$ the normalized $L^2$ norm of a translate difference of $d_j$ is at most
$C\min(1,2^{(j-i)/2})\|d_j\|_2$, since $d_j$ is constant on cells of width $w2^{-j}$. The sum of $R
D_J/l$ at level $i$ is bounded by a constant times the supremum of the squared translate differences
of $s_i$ at these displacements, by the double integral formula for variance and bounded overlap of
the $J$'s. Summing, the discrete convolution bound gives $C(1+q)^2\sum_{j\le P}\|d_j\|_2^2$ since the
weights for $j\le i$ decay geometrically and there are at most $q$ later ones. This proves
\eqref{oscS}.

Take $\epsilon=1/100$. On cells with $\varepsilon_J\le n^{-10}$,
$D_J^{2-2\epsilon}\le D_J\,O_*(n^{-(11/10)(1-2\epsilon)})$. The other cells have total relative weight
$O(n^{-90})$ per band. By \eqref{oscS},
\[
 \sum_i\frac1l\sum_{\rm cells}R D_J^{2-2\epsilon}=O_*(n^{-2.078}).
\]
From \eqref{smooth}--\eqref{quadr} and Cauchy--Schwarz, the normalized total error after multiplication by $t$ is at most
\[
 C t m(2^{-q/3}+\rho^4)+O_*(t\sqrt m\, n^{-1.039})=o(v).
\]
The integrals of $U_f+\frac12\int K_f s_i^2\,dx$ are precisely the horizontal integrals of $a_i
Z_i(x,f(x))(1+s_i^2/2)$ including the band amplitude. This equality holds simultaneously by smoothness
at fixed cutoff and the box realization, first for fixed graphs and then by uniform approximation,
since the cell averages of slopes are endpoint differences. This proves \eqref{rotcomp}.
\end{proof}
\section{The block factor and its iteration}\label{join2}
\begin{proposition}\label{sharpblock}
For every fixed $\zeta>0$, with high probability under \eqref{bigblock}, every path in $[-10L,10L]^2$
of chord length $l\ge L$ has cost at least
\[
 l\,\exp\left(-b+(1/2-\zeta)v\right).
\]
\end{proposition}
\begin{proof}
First use the polynomial list of pairs of endpoints on a grid of mesh $n^{-20}$ in $[-11L,11L]^2$ at
distances in $[L/2,40L]$. For each pair minimize in the larger box of Section~\ref{twolaws}. Clipping
costs $O(n^{-100})$ in relative length, since the density is uniformly bounded. Write the normalized
cost of the clipped graph as
\begin{align*}
 \av_I e^{t F}\sqrt{1+S^2}
 &=1+\av_I(t F+S^2/2)-\tfrac18\av_I S^4
   +\tfrac12\av_I(t F)^2+\tfrac12\av_I t F S^2+o(v).
\end{align*}
Indeed $\|tF\|_\infty=O_*(n^{-1/2})$, $\|tF\|_2=O_*(n^{-1})$ and $\|S\|_\infty\le\rho$. These control
the integrated cubic remainder, products of $(tF)^2$ with $S^2$, products of $tF$ with $S^4$ and sixth
powers of slope by $o(v)$. Fix $0<\eta<\zeta$ in Lemma~\ref{three}. Substitute Lemma~\ref{norm} and
use the lower bound for $tT^\circ+E_I$. This gives
\begin{align*}
 \av_I e^{t F}\sqrt{1+S^2}
 &\ge 1-b-\tfrac18\av_I S^4+\tfrac12\av_I(t F)^2
      +\tfrac12\sum_i\av_I tF_i(S^2-S_{i+q}^2)+o(v)\\
 &\ge 1-b+\left(-\tfrac16+\tfrac89-\tfrac29\right)b^2+
                       \tfrac{1-\eta}{2}v+o(v)
\end{align*}
by Lemma~\ref{three}. The coefficient in parentheses is $1/2$, and $b^3=o(v)$. Taking $\eta<\zeta$
gives room to round arbitrary endpoints to the list, attaching two straight segments of total cost
$O(n^{-20})$. This proves the assertion.
\end{proof}

\subsection{Random deletions with bounded changes}
Let $g=\lceil80\log_2 n\rceil$ as before. Partition $N=JM$ scales into $J$ consecutive groups of
length $M$. In each place $r=\lfloor M/(4g)\rfloor$ slots of length $g$ just after its first $\lfloor
3M/8\rfloor$ indices and select one uniformly for deletion. Selections are independent of the field
and of each other. The active runs have lengths in $[M/3,2M]$. To obtain an error $o(t^2)$ per scale
we modify the deletion at rare extreme values.

Fix a location. Write $z_i$ for its field sum in slot $i$ of a group. Set $p_i=\max(-n,\min(n,z_i))$
and write $\bar p=r^{-1}\sum_i p_i$. For the chosen index $U$ add
\[
 \frac r{r-1}(\bar p-p_U)
\]
to the original field, doing this in all groups. Equivalently, use $z_U-p_U$ on the selected slot and
$z_i+p_i/(r-1)$ on the others. Call the sum $\widetilde X$. Conditional on the full field the change
in one group is centered, bounded by $4n$ and has second moment at most $4r^{-1}\sum_i z_i^2$. Since
$tn=o(1)$ the ordinary second-order exponential bound yields
\[
 \log \E_*\exp(t(\widetilde X(x)-X_N(x)))
 \le C t^2\frac gr\sum_{i=1}^N |Z_i(x)|^2 .
\]
Now $g/r=o(1)$. On the event \eqref{point}, evaluation on the same full-field minimizing path proves
\begin{equation}\label{clippedgap}
 \E_* C(\widetilde X)\le \exp(o(1)t^2N) C(X_N)
\end{equation}
where $o(1)$ tends to zero with $n$, uniformly in $J$.

For a fixed selection, group the selected slot with the preceding active run, including its residual
$z_U-p_U$. No slot is split between groups formed in this way. Distinct runs with their assigned
residuals use independent noises. After dilation to the start of any one run the whole field of this
run agrees, on any fixed multiple of the box of side $L$, with the weighted Gaussian active field of
\eqref{bigblock} except with probability $O(n^{-D})$ for every $D$. Indeed \eqref{point} at depth
$m+g$ implies that each slot sum has absolute value at most $C\sqrt{g(m+g)}<n$ there. Hence every
residual vanishes, and the retained slots have amplitude $r/(r-1)$. For the last run use depth $m$ if
there is no trailing slot. The range bound of two in the normalized coordinates holds even on the
exceptional event, since clipping is pointwise.

We need only the lower induction of Lemma~\ref{good}. For precision, at a site impose just condition 1 there, with product of factors
$\exp(-b+(1/2-2\zeta)v)$.
The empty case is exact. At the step for a run of length $m$ the following finer field uses dilation
$2^{m+g}$. The count of bad sites needs to be adjusted because $\log(2^{m+g})=O(n(\log n)^3)$ would
exceed the old counting budget. Use a threshold of $n_0=\lceil n(\log n)^4\rceil$ bad sites in each
ball of radius $n^{45}$. The union bound is now
\[
 C2^{2(m+g)}(C n^{90})^{n_0}(n^{-D_0})^{n_0/900}=o(n^{-D_0}).
\]
The $30L$ independence argument is unchanged. On the high probability agreement event for the first
run, density variation at fine distance $n^{45}$ is bounded by $Ct\sqrt m\,n^{45}2^{-g}=O(n^{-30})$.
Keeping the same batches of $n^5$ to $2n^5$ steps, the added length fraction from jumps and the last
remainder is $O(n_0/n^5)=o(v)$. The number of steps is at least $2^{m+g}/3$, as before. Thus
Proposition~\ref{sharpblock} absorbs the error in the margin $\zeta v$, and the induction yields the
desired lower event with probability $1-n^{-D_0}$ at the origin for every selection. For the terminal
run the same conclusion follows directly from the proposition.

Summing the logarithms of the factors uses $J(M-g)$ active scales. Uniformly in the selection the
lower bound for $\log C(\widetilde X)$ on this event is at least
\[
 \log L+N\log 2\left[-\kappa t^{4/3}+(1/2-2\zeta)t^2-o(t^2)\right].
\]
Here $t^{4/3}g/M=o(t^2)$, and the fraction of removed scales is $o(1)$. With probability at least
$1-2n^{-D_0}$ in the original field at least half the selections satisfy this bound. Combine it with
\eqref{clippedgap} and let $J\to\infty$ for fixed $t$ as in Section~\ref{restore}. Lemma~\ref{base}
implies
\[
 \lambda(t)\le\kappa t^{4/3}-(1/2-2\zeta)t^2+o(t^2).
\]
Let $t\downarrow0$, then $\zeta\downarrow0$. This proves Theorem~\ref{negative}.
\section{Consequences for closed forms and series}\label{end}
Set $x=\gamma/2$, $\Delta(x)=d_{2x}-2-2x^2$, $J(x)=\Delta(x)/(2x^{4/3})$ and $b_* =5/\sqrt6$. The
relation \eqref{identity} gives $t=2x/d_{2x}$ and $\Delta=d_{2x}\lambda(t)$. Hence Theorems~\ref{main}
and \ref{negative} give
\begin{equation}\label{jbound}
 J(x)=\kappa+O(x^{2/3}\log(1/x)),\qquad
 \liminf_{x\downarrow0}\frac{\kappa-J(x)}{x^{2/3}}\ge\frac12.
\end{equation}
Indeed $t=x(1+O(x^{4/3}))$, so $d_{2x}t^{4/3}=2x^{4/3}+O(x^{8/3})$ and $d_{2x}t^2=2x^2+O(x^{10/3})$.
Apply the bounds at this value of $t$ directly. In terms of dimension this says
\[
 \limsup_{\gamma\downarrow0}
 \frac{d_\gamma-2-2^{-1/3}\kappa\gamma^{4/3}}{\gamma^2}\le\frac14 .
\]

\begin{corollary}\label{poly}
No function $P$ with $0<P(0)<\infty$ and finite right derivative at zero can give
\begin{equation}\label{trial}
 d_{2x}=2+2x^2+2x^{4/3}
       \left(\frac{25}{81(1+x^2)^2P(w)}\right)^{1/6},
 \qquad w=\frac{b_*x}{1+x^2},
\end{equation}
even along a sequence of positive $x$ tending to zero. In particular this excludes the two trials
\[
 P_4=(1+w)^4,\qquad
 P_5=(1+w)^4+(w-1)^3\left(\frac12+\frac{4\sqrt6}{1125}w^2\right).
\]
Moreover $\Delta^6$ has no ninth-order Taylor expansion at zero with remainder $o(x^9)$.
\end{corollary}
\begin{proof}
The first limit in \eqref{jbound} forces $P(0)=25/(81\kappa^6)$. Then \eqref{trial} would imply
$J(x)=\kappa+O(x)$ along the sequence, contradicting the second bound. For the last assertion use
$\Delta^6=64x^8 J^6$. Any such Taylor expansion would give $J^6=\kappa^6+O(x)$ and the same
contradiction.
\end{proof}

\section{The second-order expansion}\label{supp}
The norm contraction \eqref{curl} was used in only one direction in
Section~\ref{join2}. We now estimate its loss. The next four sections
give the proof of our main result.
\begin{theorem}\label{exact}
With the normalization of \eqref{identity} and \eqref{op}, as $t\downarrow0$
and $\gamma\downarrow0$, respectively,
\begin{equation}\label{exacteq}
 \lambda(t)=\kappa t^{4/3}-t^2+o(t^2),\qquad
 d_\gamma=2+2^{-1/3}\kappa\gamma^{4/3}+o(\gamma^2).
\end{equation}
\end{theorem}

\paragraph{Where the two halves come from.}
Recall $b=\kappa t^{4/3}m\log2$ and $v=t^2m\log2$.
The spatial variance in \eqref{var2} accounts for $v/2$ in the logarithm
of the length. A second $v/2$ comes from optimizing the slope. We will
identify a linear Gaussian process that accounts for the covariance lost
in \eqref{curl} and compute its contribution by completing a square.
For this we need a class of graphs on which the comparison is accurate
and which still contains enough competitors. We construct these competitors
below. Lemma~\ref{ang2} gives the comparison, Lemmas~\ref{shift2}
and \ref{maximize2} evaluate the loss, and Section~\ref{full}
returns to the exponential length.

\paragraph{A single fine grid.}
Keep \eqref{bigblock} and the kernel of Section~\ref{rad}.
On a long interval use the base intervals of length $w=l/\lfloor l\rfloor$
from Section~\ref{multi2}. On a short interval $I$ of length $1\le l\le2$
take a single base interval, $w=l$. Level $j$ divides each base interval
into $2^j$ equal cells. Use
\[
 q=\lceil40\log_2 n\rceil,\quad P=m+q,\quad p=m-q,\quad
 \alpha=\kappa t^{4/3}\log2,\quad u_j=2\alpha(m-j)_+/3 .
\]
A grid interval is a nonempty union of consecutive level $P$ cells.
Cells are half open, with the last endpoint included in the last cell.
For $a>0$ let $\mathcal H_a=\mathcal H_a(I)$ consist of pinned polygons
on this fine grid with $\Lip(f)\le a\rho$, $\rho=n^{-1/2}(\log n)^{10}$,
for which there are nonnegative masses on the fine cells of total mass
$\nu(I)\le a n^{-90}l$ such that, for every grid interval $J$,
\begin{equation}\label{class}
 \left|\mathsf V_J(f')-u_{j(J)}\right|
 \le a n^{-1.095}+a\rho^2\min(1,\nu(J)/|J|).
\end{equation}
Here $\nu(J)$ sums the masses in $J$, and
\[
 \mathsf V_J(S)=\av_J(S-\av_J S)^2,\qquad
 j(J)=\max(0,\lceil\log_2(1/|J|)\rceil).
\]
A change of $O(\log n)$
in this index changes the target $u_{j(J)}$ by $O_*(n^{-2})$. The constants below may depend on
the fixed $a$. These classes are compact by projecting the closed bounded
set of pairs of knot heights and masses. All suprema on them can be
taken on countable dense subsets, using continuity on a fixed mesh.
In a bound on the absolute supremum over an empty class we use zero.
The classes needed in the lower comparison will be nonempty by
Lemma~\ref{whiteH}.

\paragraph{Why this class suffices for minimizing arcs.}
Let $f$ be a clipped minimizer on a long interval in Section~\ref{twolaws}
and $f_P$ its level $P$ interpolant. With $S=f'$,
$f_P'=\Pi_P S$ and $E_I(f_P)\le E_I(f)$. For a grid interval $J$,
\[
 \mathsf V_J(S)-\mathsf V_J(\Pi_P S)
 =\sum_{C\subset J,\ C\ {\rm level}\ P}\frac{|C|}{|J|}\mathsf V_C(S).
\]
Apply \eqref{localS2} on $J$ and the cells $C$. Since $u_{j(C)}=0$
for large $n$, the right side is at most
$O_*(n^{-1.1})+C\rho^2\min(1,\nu(J)/|J|)$, using the measure there.
Consequently $f_P\in\mathcal H_a$ for a fixed $a$.
In the rescaled boxes of Section~\ref{rad} the graphs differ by at most
$C2^{-q}$. Equations \eqref{smooth}--\eqref{znorm} and the $1/3$-power
stability estimate there give, simultaneously,
\begin{equation}\label{finechange}
 t|T^\circ(f)-T^\circ(f_P)|/l\le Ctm2^{-q/3}=o(v).
\end{equation}
Only the score is compared this way. All field values used in
Lemma~\ref{three} stay on the original clipped graph.

\begin{lemma}\label{whiteH}
On each short interval there is a finite deterministic set
$\mathcal D\subset\mathcal H_a$ for a fixed $a$, on the coarser mesh
of depth $p=m-q$, with
\[
 \log|\mathcal D|\le Cp2^p,\qquad
 \frac1l\E\max_{f\in\mathcal D}\{tG_I(f)-E_I(f)\}\ge b-o(v).
\]
Here $G_I(f)=\sqrt{2\pi}\int_I\int_0^{f(x)}W(dx,dy)$, with the
orientation in Section~1.
\end{lemma}
\begin{proof}
Under $x=x_0+ly$ and $f(x)=lt^{2/3}F(y)$ the score has the law of
$lt^{4/3}(G(F)-E(F))$ as a process in $F$. We first work in these
unit-interval coordinates.

\paragraph{Step 1. Compare arbitrary equal meshes with dyadic meshes.}
For an integer $h\ge1$ let $U_h$ consist of functions pinned at $0,1$
that are affine on each of $h$ equal subintervals. For any fixed $C_1$
we claim
\begin{equation}\label{nongrid}
 A(h,\theta):=\E\sup_{F\in U_h}\{G(F)-\theta E(F)\}
 =\theta^{-1/3}\kappa\log h+O(\log n),
 \quad h\le 2^m n^{C_1},\quad 1/2\le\theta\le2 .
\end{equation}
For the lower bound write $h=\sum_k 2^{r_k}$ in binary with decreasing
$r_k$. Pin also at the joints of intervals of lengths $a_k=2^{r_k}/h$.
The restricted mean is $\theta^{-1/3}\sum_k a_k A_{r_k}$ by scaling.
Since $\sum_k a_k\log(1/a_k)\le C$ by geometric decay, \eqref{op}
gives the lower bound with error $O(1)$.

For the upper bound let $I_s$ be interpolation at level
$s=\lceil\log_2 h\rceil+q$ and put $R_s=1-I_s$.
Use two independent copies $G_1,G_2$ of $G$. The key comparison is
\[
 \E|G(F)-G(H)|^2
 \le 2\pi\big(\|I_s(F-H)\|_1+\|R_s(F-H)\|_1\big).
\]
The right side is exactly the increment variance of
$G_1(I_s F)+G_2(R_s F)$. The map $F\mapsto G(F)$ is nonlinear,
so this comparison avoids identifying a difference of white-noise
integrals with the integral of an interpolation error.
To see the difficulty directly, take
$F(x)=(1-6|x-1/6|)_+$ and $H(x)=F(x)+6\min(x,1-x)$
in $U_6$. Then $R_s F=R_s H$ for $s\ge2$. At $x=1/6$ the
interpolation errors both equal $8/(3\cdot2^s)$, since the kink is
one or two thirds of the way across its cell. Yet the two strips
between each graph and its interpolant are disjoint there and have
positive thickness on a neighborhood. With a common noise, the
difference of the two strip integrals therefore has positive variance.

By Jensen, $E(I_s F)\le E(F)$. Therefore Gaussian comparison with drift, for
$\eta=n^{-2}$, gives
\[
 A(h,\theta)\le(\theta-\eta)^{-1/3}A_s+
 \E\sup_{F\in U_h}\{G_2(R_s F)-\eta E(F)\}.
\]
We bound the second term without assuming any estimate for $A(h,\theta)$.
On each interpolation cell integrate the derivative from a cell endpoint
to get $\|R_s H\|_1\le 2^{1-s}\|H'\|_2$.
Consequently, for $r>0$ and $K_s=(h2^{-s})^{1/2}$,
\begin{equation}\label{resnet}
 \left\|\sup_{\|F'\|_2\le r,\ F\in U_h}|G_2(R_s F)|\right\|_{L^2(\PP)}
 \le C K_s\sqrt r .
\end{equation}
Indeed a derivative-norm ball has nets of radii $r2^{-2k}$ with
log cardinality at most $C(k+1)h$ by Euclidean volume comparison.
Start at zero and join successive approximants. At level $k$ each
increment has standard deviation at most $C\sqrt{2^{-s}r}\,2^{-k}$.
Integrating the Gaussian union bound and summing the resulting $L^2$
bounds proves \eqref{resnet}.

Take $r_0=(K_s/\eta)^{2/3}$. On the ball of radius $r_0$ use
\eqref{resnet}. On each shell $r<\|F'\|_2\le2r$, $r=2^j r_0$,
$j\ge0$, the expected positive part is at most $CK_s^2/(\eta r)$
by $(x-y)_+\le x^2/(4y)$ for $x\ge0,y>0$. Thus the second term costs
$O(K_s^{4/3}\eta^{-1/3})=o(1)$. As $\eta s=o(1)$ and
$s\log2=\log h+O(\log n)$, \eqref{op} proves \eqref{nongrid}.

\paragraph{Step 2. Measure the energy on every run of knots.}
Use the grid of Lemma~\ref{family} at depth $p$ with heights in
$2^{-4p}\Z\cap[-p,p]$. Let $F$ maximize the score on this grid.
For a run of $h$ steps of length $d=h2^{-p}$ starting at $x_0$,
subtract the chord $c$ and set
$H(y)=(F(x_0+dy)-c(x_0+dy))/d$.
The local score relative to $c$, divided by $d$, has the form
$G^{c}(H)-E(H)$ where $G^{c}$ has the law of $G$ for fixed endpoints,
by invariance of area under the shear along $c$.

To check the scaling, fix the endpoints before choosing any path.
In unit-interval coordinates, replacing the given run
by its chord changes the graph noise by the white-noise integral on
the signed strip between the two. Under
$(y,z)\mapsto(x_0+dy,c(x_0+dy)+dz)$ the Jacobian is $d^2$.
Consequently the noise difference divided by $d$ has the stated law
jointly for all residuals with the same chord. The cross term in
energy vanishes because $\int_0^1 H'=0$.

Here are the uniform estimates used for this random choice of endpoints.
For each run and each fixed pair of endpoint heights use the three
penalties $\theta=1,1\pm e$, $e=n^{-1/10}$. With probability at least
$1-C\exp(-c_0 m)$, simultaneously in all these tests,
\[
 \sup_{H\in U_h}(G^{c}(H)-\theta E(H))
 \le A(h,\theta)+C m^{3/4}.
\]
For penalty one an interior grid competitor also attains
$A(h,1)-Cm^{3/4}$ or more, with $E(H)\le Cm$, before imposing the
height box. To verify both claims, \eqref{nongrid} and height scaling
give $A(h,1/8)=O(m)$. The proof of \eqref{shell} now discards
$E>Cm$ with exponentially small error. On the remaining ball the
standard deviation is at most $C m^{1/4}$. The shifted grid spacing
is $2^{-4p}/d\le 2^{-3p}$, so rounding as in Lemma~\ref{family}
loses $o(1)$ in expected score. Gaussian concentration at threshold
$C m^{3/4}$ pays for the $\exp(O(m))$ runs and endpoint pairs.
The global maximizer has energy $O(m)$ by \eqref{shell}, hence
height $O(\sqrt m)$. The local competitors just described therefore
fit inside the height box, since their displacement from a chord is
at most $Cd\sqrt m$. Local optimality gives the lower bound for the
actual residual.

Write $V=G^c(H)-E(H)$ for this residual. The inequalities for
$V\mp eE(H)$ give
\[
 \frac{V-A(h,1+e)-Cm^{3/4}}e\le E(H)\le
 \frac{A(h,1-e)+Cm^{3/4}-V}e .
\]
Expansion of $\theta^{-1/3}$ at one and \eqref{nongrid} now give
\[
 E(H)=\tfrac{\kappa}{3}\log h+
 O\big(me+(m^{3/4}+\log n)/e\big)
 =\tfrac{\kappa}{3}\log h+O_*(n^{9/10}).
\]
Returning to original units, the slope $S$ before clipping has
$\mathsf V_J(S)=2t^{4/3}E(H)$ on the corresponding run $J$.
Since $|J|=lh2^{-p}$ and $1\le l\le2$,
$\log h=(m-j(J))_+\log2+O(q+1)$. Thus
\begin{equation}\label{knotvar}
 |\mathsf V_J(S)-u_{j(J)}|\le O_*(n^{-1.1})
\end{equation}
on every run.

\paragraph{Step 3. Pass to all grid intervals before clipping.}
The step length is $l2^{-p}$. On each dyadic parent the variance
bound gives a slope-average jump $O(\sqrt m)$ in unit coordinates.
Starting from mean zero and summing at most $p$ jumps therefore gives
$\|S\|_\infty\le Ct^{2/3}p\sqrt m=O_*(n^{1/2})$ in original units.
If $J$ has length at least $n^{12}$ steps, round outwards to a run.
Both the second moment and the squared first moment change by at most
$C\|S\|_\infty^2 n^{-12}$. The index changes by at most one.
For lengths between one and $n^{12}$ steps use the enclosing run $J'$
of length at most $3|J|$. Then
$\mathsf V_J(S)\le3\mathsf V_{J'}(S)$ by testing the mean on $J'$,
and both target variances are $O_*(n^{-2})$.
An interval shorter than a step meets at most two adjacent slopes,
whose squared difference is bounded by four times their two-step
variance. This proves \eqref{knotvar} for every grid interval.

\paragraph{Step 4. Clip and count.}
In unit coordinates stop at the first dyadic mean slope exceeding
$\sqrt m(\log n)^2$ in absolute value and replace each stopped piece
by its chord. By \eqref{bmo} and a union over at most $p$ levels the
stopped fraction is at most $Cp\exp(-c_0(\log n)^2)$, smaller than
any fixed inverse power of $n$. The jumps just bounded give clipped
slope at most $Ct^{2/3}\sqrt m(\log n)^2\le\rho$ in original units.
On every stopped interval of length $d$, the unit score lost is the
local residual score multiplied by $d$, at most $Cmd$ by Step 2.
Summing over disjoint stopped intervals bounds the total loss by
$Cm$ times the stopped fraction. If $\widetilde S$ is the clipped slope
in original units and $U$ the stopped set, assign each fine cell $C$
the mass
\[
 \nu(C)=\int_{C\cap U}(1+|S|^2/\rho^2)\,dx .
\]
The polynomial bound of Step 3 gives $\nu(I)\le n^{-100}l$.
For $r_J=\nu(J)/|J|\le1$ the changes in the first and second moments
are at most $C\rho r_J$ and $C\rho^2 r_J$. Since
$|\av_J\widetilde S|\le\rho$, the squared first moment also changes by
at most $C\rho^2 r_J$. For $r_J>1$ use
$\mathsf V_J(\widetilde S)\le\rho^2$ and $u_0=O(\rho^2)$.
This proves \eqref{class} for some fixed $a$, since
$O_*(n^{-1.1})=o(n^{-1.095})$.

Take all such grid polygons and chord replacements satisfying
\eqref{class} and the slope cap. This deterministic family has the
claimed size by Lemma~\ref{family}. On the good event it contains a
near maximizer. On its complement use one fixed member $f_*$, whose existence follows
from positive probability of the good event. In unit coordinates
$F_*(y)=f_*(x_0+ly)/(lt^{2/3})$ has
$E(F_*)\le (a\rho)^2/(2t^{4/3})=O_*(n)$, so
$\|G(F_*)-E(F_*)\|_{L^2(\PP)}=O_*(n)$ by the variance bound.
The unrestricted maximum also has polynomial second moment by
\eqref{shell}. Multiplying these norms by the square root of the
exception probability costs $o(1)$ in unit coordinates. The normalized mean is at least
$t^{4/3}(A_p-O(1))=b-o(v)$ since $qt^{4/3}=o(v)$.
\end{proof}

\section{The covariance lost in taking the norm}\label{ang}
The loss in \eqref{curl} is the angular part of a two-dimensional
increment. We compare it with the variance of a linear functional of the
slope. This will let us evaluate the loss without finding the optimizer.
All auxiliary noises below are independent of one another and of the
original field. Use unnormalized integrals and norms throughout this section.
 Write $B_f=-T^\circ(f)$ and introduce a linear Gaussian process
\[
 Z(f)=\int_I f'(x) \widetilde X_m(x,0)\,dx ,
\]
where $\widetilde X_m$ denotes an independent copy of the unweighted field. Write
$d_Y^2(f,g)=\E|Y_f-Y_g|^2$ for a centered Gaussian process $Y$. Put $D(f,g)=2\pi\|f-g\|_1$. Write
$H(d)=\int_{\R^2}|d(x)-d(y)|^2/|x-y|^2\,dx\,dy$. All pinned differences are extended by zero.

Write $\mathcal V$ for the vector Gaussian process with the kernels $(U_f,V_f)$ driven by two
independent scalar noises and weighted by $a(r)$. We use $d_{\mathcal V}^2$ for the sum of the two
increment variances. By the multiplier calculation preceding \eqref{curl} it is at most $a_+^2D$. On
short intervals the proof of Lemma~\ref{varcomp}, with the sum of the two derivative multipliers,
gives
\begin{equation}\label{vecbounds}
 d_{\mathcal V}^2\ge D-C\|f-g\|_2^2-C2^{-m}.
\end{equation}
The large-radius loss in \eqref{vecbounds} is only used for
$l\le2$, so its constant is absolute.

\begin{lemma}\label{ang2}
For either interval type, for each fixed $a>0$ there is one centered Gaussian process
$(R_f^*)_{f\in\mathcal H_a}$ such that for every $f,g\in\mathcal H_a$
\begin{align}
 |d_{B+Z}^2-d_{\mathcal V}^2|
 &\le C n^{-1-\delta} D+C n^{-\delta}H(f-g)+d_{R^*}^2,\label{angleest}\\
 l^{-1}\E\sup_{\mathcal H_a}|R_f^*|&\le n^{-10}.\label{rare}
\end{align}
Here one may use $\delta=1/200$, and $B,Z$ are independent.
Both $d^2$ and $D$ in \eqref{angleest} use the same pair $(f,g)$.
The bounds hold on the deterministic class before any path is selected.
\end{lemma}
\begin{proof}
\textbf{Step 1. Express the angular contribution as an integral.} Fix $f,g$ and write $y=(u,z)$ and
$r\in[R,2R]$, $R=2^{-i}$. Set $d=f-g$, extended by zero. Use constant zero extensions also for $f,g$
when evaluating $d(u)$ and local slopes outside $I$. In integrations defining $U,V$ retain the
restriction to $I$. We use the horizontal level $i$ cells of width $wR$,
extended outside $I$ for the noise boxes as in Section~\ref{rad}.
At each noise coordinate let
\[
 A=\big[2(|a_f||a_g|-a_f\cdot a_g)\big]^{1/2},
 \quad a_f=(U_f,V_f),\qquad
 Z_f^0=\int_I f'(x)r^{-1}K((x-u,-z)/r)\,dx .
\]
The identity
$|a_f-a_g|^2-(|a_f|-|a_g|)^2=A^2$ gives
$d_{\mathcal V}^2-d_B^2=\int a(r)^2 A^2\,du\,dz\,dr/r$ and $d_Z^2$ is the same integral of
$(Z_f^0-Z_g^0)^2$ without weights. The integral of the latter over all radii is bounded by $C H(d)$ by
the Fourier multiplier for the integrated line field. In detail Plancherel in $u,z$ gives the
multiplier $2\pi \xi^2/(\xi^2+\eta^2)$ on $|\widehat d(\xi)|^2$ as in Section~\ref{strips}, and the
integral in $\eta$ is proportional to $|\xi|$. The fractional seminorm identity follows directly by
integrating the squared translation difference. Thus changing the weight on the flat term costs at
most $O(a_+-1)H(d)$.

\paragraph{Step 2. Compare kernels when the vertical separation is small.}
Let $\beta=n^{-0.02}$. For every $u\in\R$ define
$D_R(u)=R^{-1}\av_{|x-u|\le2R}|d(x)|$.
In this step restrict $u$ to $\mathcal S_R=\{u:|d(u)|\le\beta R\}$.
Since $d$ is $2a\rho$-Lipschitz, on $\mathcal S_R$ we have
$D_R(u)\le\beta+4a\rho\le C n^{-0.02}$.
Translate the vertical coordinate by $f(u)$ in the angular integrand. On the common window of vertical size $O(R)$,
\begin{equation}\label{close}
 \left|A(u,z+f(u),r)-|Z_f^0-Z_g^0|(u,z,r)\right|
 \le C\rho D_R(u).
\end{equation}
Indeed $|\Delta U|+|\Delta V|\le C D_R$ by the mean value theorem and integration by parts against the
derivative of $d$. Here $\Delta$ denotes the value at $f$ minus the value at $g$.
In the following computation
$K_f(x)=r^{-1}K((x-u,f(x)-f(u)-z)/r)$, $K_g$ uses $g(x)$
in place of $f(x)$ with the same translation $f(u)$, and
$K_0(x)=r^{-1}K((x-u,-z)/r)$. For the sharper comparison of $\Delta V$ with $Z_f^0-Z_g^0$, write
$\Delta V=\int d'K_f+\int g'(K_f-K_g)$ with the rescaled kernels of Section~\ref{rad}. In the first
term replace $K_f$ by the flat kernel translated by $f(u)$. The derivative in $x$ of the difference is
$O(\rho/R^2)$ since $|f(x)-f(u)|\le C\rho R$ on the support. More explicitly, since $d$ vanishes at
the endpoints,
\[
 |\Delta V-(Z_f^0-Z_g^0)|\le
 \int_I |d|\,|(K_f-K_0)'|\,dx+
 \int_I |g'|\,|K_f-K_g|\,dx\le C\rho D_R(u).
\]
Finally, $A$ is the length of the difference vector with its radial squared difference removed. More
explicitly, writing $U_f=U$, $V_f=V$, the difference of the norms equals $c_1\Delta U+c_2\Delta V$
where $|1-c_1|\le C\rho^2$ and $|c_2|\le C\rho$ by integrating the gradient on the segment. It follows
that $|A^2-(\Delta V)^2|\le C(\rho^2(\Delta U)^2+\rho|\Delta U\,\Delta V|+\rho^2(\Delta V)^2)$, which
implies $|A-|\Delta V||\le C\rho(|\Delta U|+|\Delta V|)$ as follows. For $|\Delta V|\le\rho|\Delta U|$
the square bound gives
$A\le C\rho|\Delta U|$ directly. Otherwise divide by
$A+|\Delta V|\ge|\Delta V|$ and use $\rho|\Delta U|<|\Delta V|$.
The segment argument is valid up to a zero endpoint by continuity
in the cone $|V|\le a\rho U$. If both endpoints are zero, $A=0$.
This proves \eqref{close}.

In this range $\sum_i\int R D_R^2\,du\le C n^{-0.02}\|d\|_1$, with the restriction imposed at each $i$.
Indeed $|d(x)|\le C n^{-0.02}R$ on the averaging window, so use Jensen, integrate in $u$ and sum
$|d(x)|^2/R$ over $R\ge c n^{0.02}|d(x)|$. Hence the integral of the squared error is at most $C\rho^2
n^{-0.02}\|d\|_1$. Writing $W_0=|Z_f^0-Z_g^0|$, use
$|A^2-W_0^2|\le(1+\xi^{-1})|A-W_0|^2+\xi W_0^2$
after translation, with $\xi=n^{-0.01}$. The total error on these windows
is bounded by
\[
 C n^{0.01}\rho^2\beta\|d\|_1+C n^{-0.01}H(d)
 \le C n^{-1-\delta}D+C n^{-\delta}H(d).
\]
Here $n^{0.01}\rho^2\beta=n^{-1.01}(\log n)^{20}$. The translation
is used only inside a deterministic variance integral.

\paragraph{Step 3. Use a regularized quotient on the remaining windows.}
We now treat $u\notin\mathcal S_R$. The smallness of this region
is measured with the factor $R$ from integration in $z$. Put
\[
 A_0=\beta^{-1}=n^{0.02},\qquad \tau=\beta^2=n^{-0.04},
 \qquad \epsilon_0=n^{-1.09}.
\]
Pinning implies $\dist(u,\partial I)\ge\beta R/(2a\rho)>10 A_0R$.
Summing a geometric series at each $u$ gives
\begin{equation}\label{awaymass}
 \sum_i R\,|\R\setminus\mathcal S_R|\le 2\beta^{-1}\|d\|_1.
\end{equation}
Choose a fixed smooth probability density $\psi$ supported in $[-1,1]$.
For instance take a positive multiple of $K(x,0)$. Define
\[
 p_f(u)=\int_{\R} f'(x)\psi((x-u)/(A_0R))\,\frac{dx}{A_0R}.
\]
Because the zero extension of $d$ has no endpoint jumps, the Fourier
transform of its derivative is $\mathrm i\xi\widehat d(\xi)$. Thus
\begin{equation}\label{spread2}
 \sum_i R \int |p_f-p_g|^2\,du \le C A_0^{-1} H(d).
\end{equation}
Indeed $\sum_i R|\widehat\psi(A_0R\xi)|^2\le C/(A_0|\xi|)$
for $\xi\ne0$ by splitting at $A_0R|\xi|=1$ and using
$|\widehat\psi(s)|\le C/(1+s^2)$. Plancherel now gives the claim.

\paragraph{Step 4. Locate exceptional cells for a single graph.}
The following construction is made on all eligible cells before
choosing a second graph. A horizontal cell $C$ of width $wR$ is eligible
if it lies inside $I$ at distance at least $3A_0R$ from its endpoints.
Every $u\notin\mathcal S_R$ belongs to such a cell.
Let $J_C$ be the smallest union of consecutive level $i$ cells containing
$C+[-A_0R,A_0R]$, with endpoints understood up to null sets.
Then $|J_C|\asymp A_0R$, each point belongs to at most $C' A_0$
such intervals, and $J_C$ lies in $I$. For $S=f'$ define
\[
 T_C(f)=\av_{J_C}|\Pi_{i+q}S-\av_{J_C}S|^2,\qquad
 \chi_C(f)=\min\big(1,(T_C(f)/\epsilon_0-1)_+\big).
\]
This weight is continuous in the knot heights and constant in all
noise coordinates within a cell. Ineligible cells have weight zero.
The following two properties serve different purposes.

\emph{Cells on which the weight is positive occupy little space.}
For any masses witnessing \eqref{class}, orthogonality on the level
$i+q$ subcells $D'$ of $J_C$ gives
\begin{align*}
 T_C(f)
 &=\mathsf V_{J_C}(S)
   -\sum_{D'\subset J_C}\frac{|D'|}{|J_C|}\mathsf V_{D'}(S)\\
 &\le C\left(n^{-1.095}+\alpha\log n+
                  \rho^2\frac{\nu(J_C)}{|J_C|}\right).
\end{align*}
The target terms have indices differing by $O(\log n)$ since
$|J_C|\asymp A_0R$ and $|D'|=wR2^{-q}$. The subcell defects sum
against the same masses. If $\nu(J_C)\le n^{-10}|J_C|$, the right
side is $o(\epsilon_0)$. Hence at each band
\begin{equation}\label{fewcells}
 \sum_{C:\,\chi_C(f)>0} R
 \le C' n^{10} A_0^{-1}\sum_C\nu(J_C)
 \le C''n^{10}\nu(I)\le C''' n^{-80}l.
\end{equation}
Only eligible cells occur in the middle sum. No choice of witnessing
masses enters the definition of $\chi_C$.

\emph{On every eligible cell with $\chi_C(f)<1$, the slope is locally
well approximated inside the integrals.}
Put $U_0=\int_I r^{-1}K((x-u,-z)/r)\,dx$ and
\[
 N_f^1=V_f-p_f U_f,\qquad N_f^2=Z_f^0-p_f U_0,\qquad
 e_n'=\sqrt{A_0\epsilon_0}+2^{-q}.
\]
For every $u$ in the cell and every $z,r$ in the band,
\begin{equation}\label{smallnumerator}
 |N_f^1|+|N_f^2|\le C e_n' .
\end{equation}
To prove it, replace $S$ by $\Pi_{i+q}S$ in each of the three slope
integrals $V_f,Z_f^0,p_f$, keeping the graph fixed in the kernels.
The primitive of their slope difference vanishes at grid points and
is bounded by $Ca\rho R2^{-q}$. The $L^1(dx)$ norm of the derivative
of each averaging kernel is at most $C/R$, including the kernel along
$f$ by its slope cap. Integration by parts costs at most $C2^{-q}$.
Subtract $c=\av_{J_C}S$ from the projected slope. The resulting
$L^2(J_C,dx)$ norm is at most $(2\epsilon_0|J_C|)^{1/2}$.
Each kernel is supported in $J_C$ and has $L^2(dx)$ norm at most
$CR^{-1/2}$. The constant $c$ cancels from both numerators since
the density in $p_f$ integrates to one. This proves \eqref{smallnumerator}.

\paragraph{Step 5. Bound the angular error without dividing by a vanishing kernel.}
On each eligible cell set
\[
 E_f^1=\chi_C(f)\frac{N_f^1}{U_f+\tau},\qquad
 E_f^2=\chi_C(f)N_f^2 ,
\]
and set both to zero on other cells. Let $s_f=V_f/U_f$ where $U_f>0$
and $s_f=0$ otherwise. This last symbol is used only in the following
pointwise inequality. On eligible cells, $|s_f|+|p_f|\le 2a\rho$ gives
\begin{equation}\label{weightedangle}
 U_f|s_f-p_f-E_f^1|^2\le
 C\big(\rho^2\tau+(e_n')^2/\tau\big),\qquad
 |Z_f^0-p_f U_0-E_f^2|\le C e_n'.
\end{equation}
In fact $N_f^1=U_f(s_f-p_f)$ even at a zero. Subtract the regularized
quotient to write the first difference as
\[
 \frac{\tau(s_f-p_f)}{U_f+\tau}
 +\frac{(1-\chi_C(f))N_f^1}{U_f+\tau}.
\]
Use $U_f/(U_f+\tau)^2\le 1/(4\tau)$ and \eqref{smallnumerator}
whenever the second numerator is active. For the flat term the
difference is simply $(1-\chi_C(f))N_f^2$.

The two vectors have angles $\arctan s_f,\arctan s_g$ when nonzero.
Since $2(1-\cos x)\le x^2$, their angular term satisfies
$A^2\le C U_f U_g|s_f-s_g|^2$, also when a vector vanishes.
Apply \eqref{weightedangle} to each graph, using $U_f,U_g,U_0\le C$.
The angular term is supported on the intersection of the two vertical
windows and the flat term on the window about zero. Each has length
at most $CR$. Therefore
\begin{align}
 \int\big[A^2+|Z_f^0-Z_g^0|^2\big]\,dz
 &\le C R\left(|p_f-p_g|^2+\tau\rho^2+(e_n')^2/\tau\right)
 \nonumber\\[-2pt]
 &\quad+C\sum_{k=1}^2\int |E_f^k-E_g^k|^2\,dz .\label{pointwiseA}
\end{align}
The last integrals may be extended to the whole vertical line by
nonnegativity. With independent white noises $W_k$ of control
$du\,dz\,dr/r$, define one process
\[
 R_f^*=C_*\sum_{k=1}^2\int_{2^{-m}}^1\int_{\R^2}
 E_f^k(u,z,r)\, W_k(du,dz,dr).
\]
For $C_*$ sufficiently large, its increment variance dominates the
integrated last term of \eqref{pointwiseA}, including bounded band
weights. This uses the full integration domain for each graph separately.
By \eqref{awaymass} and \eqref{spread2}, the remaining terms cost at most
\[
 C A_0^{-1}H(d)+
 C\beta^{-1}\left(\tau\rho^2+\frac{A_0\epsilon_0+2^{-2q}}{\tau}\right)\|d\|_1 .
\]
The three coefficients of $\|d\|_1$ are of orders
$n^{-1.02}(\log n)^{20}$, $n^{-1.01}$ and at most $n^{-79}$.
Together with Step 2 this proves \eqref{angleest}.

\paragraph{Step 6. Take a single maximum before allowing the cells to vary.}
For the expectation in \eqref{rare} we can use a larger family of
boxes than in \eqref{znorm}. On each band and each eligible horizontal
cell, take all vertical windows $[(k-6)R,(k+6)R]$ with integer
$|k|\le 10+2l/R$. This deterministic list contains a window covering
the entire vertical support of each individual kernel there. Indeed
$|f|\le a\rho l\le l$ by pinning and the variation of $f$ over the
cell and its $2R$ neighborhood is at most $6a\rho R$. The flat kernel
uses the window at zero. Include both noises in the list. Its size is
at most $C m(1+l)^2 4^m$.

Let $Z_{\max}$ be the maximum of the noise norms in \eqref{smooth}
over this list. By the uniform Gaussian tail there and a union bound,
$\E Z_{\max}\le C\sqrt{m+\log(2+l)}\le C'\sqrt m$.
There is no independence requirement between the boxes.
In rescaled coordinates all ingredients of $N_f^1,N_f^2$ have bounded
derivatives through order two in the noise variables. The scalar
$\chi_C(f)$ needs no differentiation. The positive denominator is
at least $\tau$, so each kernel $E_f^k$ has $C^2$ norm at most
$C\tau^{-3}$. Work separately on each horizontal cell, including
one-sided boundary values. Their interfaces have zero control measure.
The box construction in \eqref{smooth} applies first on a countable
dense subset of the compact label set. It extends continuously in
the knot heights for each fixed $n$, since $\chi_C$ is continuous
and the denominator is positive. Each label admits a window with
spare vertical margin, which also works on a neighborhood of it.
Such local versions agree on overlaps by equality on a countable
dense set and continuity.

For every realization in this construction \eqref{fewcells} gives
\[
 \frac{1}{l}\sup_f|R_f^*|
 \le C\tau^{-3} Z_{\max}\sup_f
      \sum_i\sum_{C:\,\chi_C(f)>0}\frac{R}{l}
 \le C\tau^{-3} Z_{\max}m n^{-80}.
\]
Taking expectation gives $C n^{0.12}m^{3/2}n^{-80}\le n^{-10}$
for all sufficiently large $n$. This proves \eqref{rare}.
\end{proof}

\section{Completing the square with the linear noise}\label{tilting}
Write $B_{\cdot+z}(f)=B_{f+z}$. The Gaussian process $B$ need
not be invariant under a shift by a graph $z$. We first bound the
effect of this shift on increments.
\begin{lemma}\label{shift2}
Let $z$ be a pinned Lipschitz function with $\Lip(z)\le n^{-0.9}=:\omega$.
For pinned $f,g$ of slope at most $a\rho$,
\begin{equation}\label{shear}
 |d_{B_{\cdot+z}}^2(f,g)-d_B^2(f,g)|
 \le C n^{-1.1} D(f,g).
\end{equation}
\end{lemma}
\begin{proof}
Use $d=f-g$ and the zero extensions from Section~\ref{ang}.
Write $(u,y)$ for the noise coordinates so that $z$ denotes only the
shift. We treat the first component and the correction to its norm separately.

\paragraph{The first component.}
At radius $r$ the inner product of $U_f$ and $U_g$ is
\[
 \int_{I^2} J((x-x')/r,(f(x)-g(x'))/r)\,dx\,dx',
 \quad J(v)=\int_{\R^2}K(y)K(y+v)\,dy .
\]
For fixed $x,x'$ with $|x-x'|\le2r$, put
$k(s)=J((x-x')/r,s)$, $a_1=d(x)/(2r)$, $a_2=d(x')/(2r)$
and $c=((f+g)(x)-(f+g)(x'))/(2r)$.
The integrand of the squared difference is
\[
 F(c)=k(c+a_1-a_2)+k(c-a_1+a_2)
      -k(c+a_1+a_2)-k(c-a_1-a_2).
\]
The function $k$ is even and smooth with uniformly bounded derivatives,
so $F'(0)=0$. Applying a finite difference in each variable to $k''$
gives
$|F''|\le C\min(1,|a_1|)\min(1,|a_2|)$.
Since $|c|\le C\rho$ and the translation changes $c$ by at most $2\omega$,
the change in $F$ is bounded by this last product times $C\rho\omega$.
Outside $|x-x'|\le2r$ all terms vanish.
Use $2ab\le a^2+b^2$ and integrate in both coordinates. Summing over
bands, including the bounded weights, costs at most
\[
 C\rho\omega\int_I\sum_{i=1}^m R\min(1,|d(x)|/R)^2\,dx
 \le C\rho\omega\|d\|_1,\qquad R=2^{-i}.
\]

\paragraph{The correction to the first component.}
Set $J_f^0=(U_f^2+V_f^2)^{1/2}-U_f$. Translate the vertical
noise coordinate of the shifted kernels by $z(u)$.
Let $D_R(u)$ be the average in Step 2 of Lemma~\ref{ang2},
$L_R=\min(1,D_R(u))$, and $\Delta U=U_f-U_g$, with the same
convention for the other kernels. Before and after the shift,
\[
 |\Delta U|+|\Delta V|\le C L_R,\qquad |\Delta J^0|\le C\rho L_R .
\]
Indeed the first estimate uses the integration by parts in
\eqref{close} when $D_R<1$ and bounded kernels otherwise. For the
second use the gradient bound $C\rho$ for
$(U^2+V^2)^{1/2}-U$ on the cone $U\ge0$, $|V|\le(a+1)\rho U$.
The bound extends to its vertex by continuity. Each $U,V$ changes
by $O(\omega)$ since $|z(x)-z(u)|\le2R\omega$ on the support.
Thus the changes in $\Delta U,\Delta J^0$ are bounded by
$C\min(\omega,L_R)$ and $C\rho\min(\omega,L_R)$, respectively.

The difference of the two squared increments beyond the first component
is obtained by changing $2\Delta U\Delta J^0+(\Delta J^0)^2$.
Its absolute change is bounded by
$C\rho L_R\min(\omega,L_R)\le C\rho\omega^{4/5}L_R^{6/5}$.
The union of the vertical supports has length $O(R)$ even if disconnected.
On $|x-u|\le2R$, the oscillation of $s(x)=|d(x)|/R$ is at most
$8a\rho<1$. Either every value exceeds one or all values are at most two.
In either case Jensen gives
$L_R^{6/5}\le 2^{6/5}\av_{|x-u|\le2R}\min(1,s(x))^{6/5}$.
For $\beta>1$ and $b_0\ge0$ the geometric sum satisfies
$\sum_i R\min(1,b_0/R)^\beta\le C_\beta b_0$, by splitting at $R=b_0$.
Integrating first in $u$ and then summing bounds the correction by
$C\rho\omega^{4/5}\|d\|_1$. Since
$\rho\omega^{4/5}=n^{-1.22}(\log n)^{10}$, this proves \eqref{shear}.
\end{proof}

For a centered Gaussian process $Y$ and deterministic class $\mathcal C$
write
\[
 \mathfrak M(Y,\mathcal C)=l^{-1}\E\sup_{f\in\mathcal C}
                   (tY_f-E_I(f)).
\]
Sums of auxiliary processes below use independent copies.
The following estimates have opposite directions because they serve
different purposes. We need an upper bound on the gain of a minimizer
and a lower bound on the gain available to a constructed path.

\begin{lemma}\label{maximize2}
On long intervals, for every fixed $a$ with nonempty $\mathcal H_a$,
$\mathfrak M(B,\mathcal H_a)\le b-v/2+o(v)$.
On short intervals, for sufficiently large fixed $a$,
$\mathfrak M(B,\mathcal H_a)\ge b-v/2-o(v)$.
\end{lemma}
\begin{proof}
\textbf{Step 1. Add the missing noise.}
We first show, for either interval type in the upper bound and for
a short interval in the lower bound,
\begin{align}
 \mathfrak M(B+Z,\mathcal H_a)&\le b+o(v),\label{bothupper}\\
 \mathfrak M(B+Z,\mathcal D)&\ge b-o(v).\label{bothlower}
\end{align}
The number $h=(l/w)2^P$ of fine steps meets the size bound in \eqref{nongrid} with $C_1=46$ for large $n$ and satisfies
$\log h=m\log2+O(\log n)$. By \eqref{nongrid} and height scaling, the
mean of the optimum over all pinned polygons on that grid with
noise $\sigma G_I$, divided by $l$ and with the factor $t$ as in
$\mathfrak M$, is
\[
 (t\sigma)^{4/3}(\kappa\log h+O(\log n))=b+o(v)
\]
whenever $|\sigma^2-1|\le C((a_+-1)+n^{-1-\delta})$.
Indeed $b(a_+-1)=O(t^{4/3}\log n)$ and
$t^{4/3}\log n/v=O((\log n)^{-2})$, while
$bn^{-1-\delta}/v=O(n^{-\delta})$.

For an independent linear process of increment variance
$Cn^{-\delta}H(f-g)$ the extra normalized cost is
$O(t^2 n^{-\delta}(1+\log h))=o(v)$. Here are the trace details.
In a basis $(e_j)$ orthonormal for $\int_I f'g'$ and extended by zero,
\[
 \sum_j\int_\R |e_j(x+s)-e_j(x)|^2\,dx
 \le \min(hs^2,Cl|s|,Cl^2).
\]
The first bound follows by integrating each derivative. For $|s|\le l$
use Bessel's inequality for the integral of the derivatives between
$x$ and $x+s$ and a set of $x$ of length at most $2l$.
For $|s|>l$ use disjoint translates and
$\sum_j\int e_j^2\le Cl^2$, again by Bessel.
Integrating against $ds/s^2$ gives $\sum_j H(e_j)\le Cl(1+\log h)$.
A linear process of variance $Q(f)$ for a nonnegative quadratic form
$Q$ can be realized by a Gaussian vector with that covariance in this
basis. Completing the square as in Lemma~\ref{comparison} adds exactly
$t^2\sum_j Q(e_j)/(2l)$ to the unrestricted white optimum. This uses
the stationarity of the increments of $G_I$ and independence of the vector.

By \eqref{angleest}, $d_{B+Z}^2$ is dominated by the sum of
$(a_+^2+Cn^{-1-\delta})D$, $Cn^{-\delta}H$ and $d_{R^*}^2$.
Apply comparison, remove the last process on $\mathcal H_a$
at cost at most $tn^{-10}$ by \eqref{rare}, then enlarge to the
unrestricted mesh for the first two. This proves \eqref{bothupper}.

For \eqref{bothlower}, on $\mathcal D$ let $Y$ have independent
components with increment variances
\[
 Cn^{-1-\delta}D,\quad Cn^{-\delta}H,\quad
 C\|f-g\|_2^2,\quad d_{R^*}^2,\quad C2^{-m}\ind_{\{f\ne g\}} .
\]
Use a multiple of $G_I$, two linear processes, a copy of $R^*$
and independent labels of variance $C2^{-m}/2$, respectively.
By \eqref{vecbounds} and \eqref{angleest} the increment variance of
$B+Z+Y$ dominates $D$. Hence
$\mathfrak M(B+Z+Y,\mathcal D)\ge b-o(v)$ by Lemma~\ref{whiteH}.
For $B+Z+2Y$ the upper comparison still costs $b+o(v)$, since
$l\le2$, the $L^2$ trace term costs $O(t^2l)=o(v)$ and the
label cost is $O(t\sqrt{2^{-m}\log(2|\mathcal D|)})=o(v)$ by
$p=m-q$. Explicitly, put
$J(u)=\mathfrak M(B+Z+uY,\mathcal D)$ with the same $Y$ for all $u$.
It is convex as a mean of maxima of affine functions of $u$. Thus
$J(0)\ge 2J(1)-J(2)\ge b-o(v)$, which is \eqref{bothlower}.

\paragraph{Step 2. Compute the cost of a translation of the slope.}
Let $Y_0=\Pi_P\widetilde X_m(\cdot,0)-\av_I\widetilde X_m(\cdot,0)$.
Then $Z(f)=\int_I f'Y_0$ on the grid.
Set $c_\omega(y)=\max(-\omega/2,\min(y,\omega/2))$ and define the
pinned polygon $z$ by
\[
 z'=c_\omega(tY_0)-\av_I c_\omega(tY_0),\qquad z(\inf I)=0 .
\]
It is independent of $B$, and $\Lip(z)\le\omega$.
Each value of $tY_0$ has variance $O(v)$.
Since $\omega^2/v\asymp n^{0.2}/(\log n)^3$,
$\E\av_I|z'-tY_0|^2=O_D(n^{-D})$ for every fixed $D$ by Gaussian tails
and centering. The error in replacing $tZ(f)/l$ by $\av_I f'z'$
has the same arbitrary polynomial savings in expected absolute supremum
over each slope-capped class by Cauchy--Schwarz.

Orthogonality gives
\[
 \E\av_I |z'|^2=v+o(v).
\]
Before projection the trace $t\widetilde X_m(\cdot,0)$ has point
variance $v$. The projection loss is at most
$C t^2(w2^{-P})^2 2^{2m}$ by integrating the derivative variance,
and the mean subtraction costs at most $Ct^2/l$ by the line covariance
bound from Section~\ref{trace}. Both are $o(v)$.
For each fixed $a$ and large $n$,
$\mathcal H_a\pm z\subseteq\mathcal H_{a+1}$. The slope cap is preserved
with this enlargement, the same masses work, and
$|\mathsf V_J(f'\pm z')-\mathsf V_J(f')|
 \le 2a\rho\omega+\omega^2=o(n^{-1.095})$.

After the replacement, set $f=h+z$. The exact identity is
\[
 tB_f+\int_I f'z'-E_I(f)=tB_{h+z}-E_I(h)+E_I(z).
\]
In the long-interval upper bound apply \eqref{bothupper} on
$\mathcal H_{a+1}$ and restrict the shifted labels to $h\in\mathcal H_a$.
This gives $\E_z\mathfrak M(B_{\cdot+z},\mathcal H_a)\le b-v/2+o(v)$.
For a short interval take $\mathcal D\subset\mathcal H_{a_0}$ from
Lemma~\ref{whiteH}, and $a\ge a_0+1$. Use \eqref{bothlower} and
$\mathcal D-z\subseteq\mathcal H_a$ to get the lower bound
$\E_z\mathfrak M(B_{\cdot+z},\mathcal H_a)\ge b-v/2-o(v)$.

\paragraph{Step 3. Remove the translation.}
Put $A=\mathfrak M(B,\mathcal H_a)$ and
$D_0=\E_z\mathfrak M(B_{\cdot+z},\mathcal H_a)$.
For each fixed $z$ compare the two processes in either direction using
Lemma~\ref{shift2} by adding to the dominating side an independent
$U$ with $d_U^2=Cn^{-1.1}D$. Even with amplitude $\log n$,
the augmented optimum has upper bound $b+o(v)$ by \eqref{curl} and
Step 1, since $n^{-1.1}(\log n)^2=o(n^{-1-\delta})$.
The drift on both sides is $-E_I(h)$ and the common shift preserves
$D(h_1,h_2)$. Convexity between amplitudes zero and $\log n$, followed
by averaging in $z$, yields, with $r_0=1/\log n$,
\[
 A\le(1-r_0)D_0+r_0(b+o(v)),\qquad
 D_0\le(1-r_0)A+r_0(b+o(v)).
\]
Use the first inequality on long intervals. On short intervals subtract
$r_0(b+o(v))$ in the second and divide by $1-r_0$.
As $r_0v=o(v)$, both assertions follow.
\end{proof}

\section{Recovering both sides of the block expansion}\label{full}
\begin{proof}[Proof of Theorem~\ref{exact}]
By Lemma~\ref{base}, the asymptotic logarithmic length per band
is $-\lambda(t)\log2$. A lower bound
on every path gives the upper bound on $\lambda$. For the other
direction we construct a path for each of a polynomial number of
prescribed segments. All tolerances below are fixed before $n$ tends
to infinity.

\paragraph{Step 1. Bound the length of every path from below.}
Consider the long frames in Proposition~\ref{sharpblock}. On each,
Lemma~\ref{maximize2} and Gaussian concentration give
\[
 \sup_{h\in\mathcal H_a}\frac{t B_h-E_I(h)}l
 \le b-v/2+o(v).
\]
The concentration cost is $O(t\sqrt{\log n/l})=o(v)$ by the variance
bound in Section~\ref{rad}. Take a fixed $a$ large enough to contain
the interpolated minimizers. By \eqref{finechange} and the decrease
of energy under interpolation, the same upper bound holds for each
original clipped minimizer $f$. For these graphs
$\av_I tF+\tfrac12\sum_i\av_I tF_i S_{i+q}^2=-tB_f/l+o(v)$ by
\eqref{rotcomp}. Substitution into the length expansion of
Proposition~\ref{sharpblock} therefore gives
\[
 \frac{\LL(f)}l\ge
 1-b+\frac v2+
 \left(-\frac16+\frac89-\frac29\right)b^2+\frac v2+o(v)
 =1-b+\tfrac12 b^2+v+o(v),
\]
where $\LL(f)$ denotes the cost of the graph. The last three
moment terms use \eqref{four2}--\eqref{var2}. Since
$b^3+bv+v^2=o(v)$, the clipping and endpoint estimates of
Proposition~\ref{sharpblock} give the factor
$\exp(-b+(1-\zeta)v)$ for every fixed $\zeta>0$.
All estimates are uniform in the deterministic amplitudes in
\eqref{bigblock}, in the sense of a bound on failure probability
for each choice. Thus in Section~\ref{join2} we may replace $1/2-\zeta$
by $1-\zeta$ and $1/2-2\zeta$ by $1-2\zeta$. For a retained run of length $m$, its contribution to the logarithmic
bound is $m\log2[-\kappa t^{4/3}+(1-2\zeta)t^2]$. The total retained
length in bands is $J(M-g)$, and $t^{4/3}g/M=o(t^2)$.
The same compensated deletion bound \eqref{clippedgap} applies.
For fixed $t$ and all large $J$, with probability bounded away from zero,
\[
 \frac{\log C(X_N)}{N\log 2}\ge
 \frac{\log(L/2)}{N\log 2}
 +(1-g/M)[-\kappa t^{4/3}+(1-2\zeta)t^2]-o(t^2).
\]
The last error is uniform in $J$ by \eqref{clippedgap}.
Sending the number of
groups to infinity, then $t$ to zero and $\zeta$ to zero gives
\begin{equation}\label{lambda2up}
 \limsup_{t\downarrow0}\frac{\lambda(t)-\kappa t^{4/3}}{t^2}\le -1 .
\end{equation}

\paragraph{Step 2. Construct a graph for the opposite inequality.}
Fix a long frame and divide $I$ into base intervals $I_r$ of length
$w$. On each $I_r$ take $\mathcal H_a(I_r)$ for the fixed $a$ in
the short-interval part of Lemma~\ref{maximize2}. Concatenate these
graphs, pinning to zero at each joint. Define
$B_f^{\rm sum}=\sum_r B^{I_r}_{f|_{I_r}}$, where $B^{I_r}$ is the
negative norm integral from Section~\ref{ang} with the horizontal
integration restricted to $I_r$, using the same noise on all
pieces. The norm is taken \emph{before} summing.
Write $Q_r(g)=t B^{I_r}_g-E_{I_r}(g)$ and
$\mathcal C_r=\mathcal H_a(I_r)$. Compactness and continuity give,
for each realization of the field,
\[
 \max_{(f_r)\in\prod_r\mathcal C_r}\sum_r Q_r(f_r)
 =\sum_r\max_{g\in\mathcal C_r}Q_r(g).
\]
Linearity of expectation thus gives an expected maximum divided by $l$ of at least
$b-v/2-o(v)$, without probabilistic independence between adjacent pieces.
For each label, positivity of $K$ gives
\[
 \sum_r \sqrt{(U_f^{I_r})^2+(V_f^{I_r})^2}
 \le(1+C\rho^2)\sum_r U_f^{I_r}=(1+C\rho^2)U_f .
\]
The variance is at most $Cl$. Concentration as in Step 1 gives, with
high probability on any prescribed polynomial list, a polygon with
\begin{equation}\label{testpath}
 Q_f:=(t B_f^{\rm sum}-E_I(f))/l\ge b-v/2-o(v).
\end{equation}
Every estimate below is uniform over all labels satisfying this inequality.

\paragraph{Step 3. Return to the original field on this polygon.}
Use the common level $i$ partition of the base intervals.
For $S=f'$ and $S_i=\Pi_i S$, we have $S_0=0$ and $S_P=S$.
Summing the mass witnesses in \eqref{class} proves the first hypothesis
of Section~\ref{mart}, since each level cell lies in a single base
interval and $|j(J)-i|\le1$ there. In particular, with $\sigma=1.095$,
\[
 E_I(f)/l=\tfrac12\av_I S^2=b/3+O_*(n^{-\sigma}).
\]
We claim that uniformly over the product class,
\begin{equation}\label{productnorm}
 -tB_f^{\rm sum}/l
 =\av_I tF+\tfrac12\sum_{i=1}^m\av_I t F_i S_{i+q}^2+o(v).
\end{equation}
Here is a direct check, including the joints of the short intervals.
Use the horizontal noise cells and their enlargements $J$ from
Section~\ref{rad} on the entire long interval. The concatenated
graph is continuous with slope bounded by $a\rho$. The common
noise-box bound \eqref{znorm} applies to the entire graph. We use
two separate estimates according to whether $J$ meets a joint.

\emph{Away from joints.} Each noise coordinate receives a contribution
from a single base interval. Use the calculation of \eqref{quadr}
with $\epsilon=1/100$ and $s_i=S_{i+q}$. The first bound in
\eqref{oscS} applies on the full interval since its proof uses only
$\sum_{j=0}^P\|d_j\|_2^2\le a^2\rho^2$, with $d_0=S_0$.
For the second bound, $J$ is a union of fine cells inside a single
base interval. Apply \eqref{class} on $J$ and its level $i+q$ subcells
to obtain
\[
 D_J\le C n^{-\sigma}+C\rho^2\min(1,\nu(J)/|J|).
\]
Here $O(\alpha\log n)=o(n^{-\sigma})$ is absorbed and $\nu$
sums the witnesses of the individual intervals. By bounded overlap,
the cells with mass ratio above $n^{-10}$ have total weight
$\sum R/l=O(n^{-80})$ per band. On the others use
$D_J^{1.98}\le C n^{-0.98\sigma}D_J$. Thus
\[
 \sum_i\sum_{J\ {\rm away}}\frac{R}{l}D_J^{1.98}
 \le O_*(n^{-1-0.98\sigma})+O(m n^{-80}).
\]
By \eqref{smooth} and Cauchy--Schwarz with \eqref{znorm}, this part
of the error in \eqref{productnorm} is
\[
 O_*\big(tm(2^{-q/3}+\rho^4)
       +t\sqrt m\,n^{-(1+0.98\sigma)/2}\big)=o(v)
\]
since $1+0.98\sigma=2.0731>2$.

\emph{At joints.} Include the two outer endpoints as joints.
There are at most $C l$ affected cells per band, as each joint lies
in a bounded number of enlarged intervals. Each cell meets the
support of kernels from at most a constant number of base intervals.
For any one of these partial kernels write $U,V$ for its two components.
In rescaled coordinates,
\begin{equation}\label{jointnorm}
 \big\|(U^2+V^2)^{1/2}-U\big\|_{C^2}\le C\rho^2 .
\end{equation}
Indeed $|V|\le a\rho U$ and, for derivatives of orders one and two,
$|\partial^k V|\le C_\epsilon\rho U^{1-\epsilon}$,
$|\partial^k U|\le C_\epsilon U^{1-\epsilon}$ as in
Section~\ref{rad}. For $U>0$ write the difference as
$U j(V/U)$, $j(s)=\sqrt{1+s^2}-1$.
Here $|j(s)|\le Cs^2$, $|j'(s)|\le |s|$, $|j''(s)|\le1$.
Differentiation gives a bound $C_\epsilon\rho^2 U^{1-2\epsilon}$
through order two, extending across zeros as in Section~\ref{rad}.
The term $\int K_f S_{i+q}^2\,dx$ in the same box also has
$C^2$ norm $O(\rho^2)$ by the slope cap. The horizontal components
sum exactly to $U_f$. If $\mathcal J_i$ is the collection of affected
cells on band $i$, the joint contribution is therefore at most
\[
 C t\rho^2\sum_i
 \left(\sum_{\mathcal J_i}R/l\right)^{1/2}
 \left(\sum_{\mathcal J_i}R Z_{\rm box}^2/l\right)^{1/2}
 \le C' t\rho^2\sum_i 2^{-i/2}=o(v).
\]
This uses only the simultaneous box estimate \eqref{znorm} for
the full concatenated graph. In particular no estimate from
\eqref{class} is imposed across two base intervals.
This proves \eqref{productnorm}.
In particular, with $F_i=a_i Z_i(\cdot,f(\cdot))$, the last sum
in \eqref{productnorm} is at most
$Ct\rho^2\sum_i\|F_i\|_2=O_*(n^{-3/2})$ in absolute value by
\eqref{reset}. Rearrange \eqref{testpath} and \eqref{productnorm}
using $E_I(f)/l=b/3+O_*(n^{-\sigma})$. This gives
\begin{equation}\label{meanall}
 \av_I tF\le-4b/3+O_*(n^{-\sigma}).
\end{equation}
The crude bound on the mixed term suffices here. We retain that term
when estimating length in Step 5.

\paragraph{Step 4. Transfer the field estimates by a nonnegative remainder.}
We show that \eqref{meanall} forces \eqref{mean2} and
\eqref{tailcommon} for the chosen graph. The only information about
its selection used in this step is \eqref{meanall}. We work
simultaneously for all $0\le i\le m$ with norms for $dx/l$. All inequalities for
piecewise constant functions below are understood cell by cell.

\emph{A local comparison for the last $m-i$ bands.}
Write $W_i=\Pi_i[(S-S_i)^2]$. For an $i$-cell $J$ let $c_J$ be
the affine interpolant of $f$ at its two endpoints. Define
\[
 H_i|_J=t\av_{x\in J}X_{i,m}(x,c_J(x)).
\]
The chord estimate after \eqref{projection} gives $\|H_i\|_2\le Ct$.
We claim that for deterministic $r_n=O_*(n^{-5/4})$, simultaneously
on the whole product class,
\begin{equation}\label{chordtail}
 |t\Pi_i F_{i,m}-H_i|
 \le \alpha(m-i)+W_i/2+r_n
\end{equation}
with high probability. For $i=m$ the left side vanishes.

For $i<m$ dilate both coordinates by $2^i$ and place the cell at
$[0,w]$. The suffix has the law of a field $Y$ with $m-i$ bands
and the inherited amplitudes. Let $c$ be a fixed affine function in
these coordinates. Every possible residual $g=f-c_J$ after dilation
is already a pinned polygon with $2^{P-i}=2^{m-i+q}$ equal steps
and slope at most $2a\rho$. For either sign consider
\[
 \sup_g\left\{
 \pm t\av_{[0,w]}[Y(x,c(x)+g(x))-Y(x,c(x))]
 -\frac12\av_{[0,w]}|g'|^2\right\}
\]
over all such residual polygons. The common affine term cancels
from the $L^1$ distance of any two graphs. After normalization to
length one, Lemma~\ref{varcomp} and Gaussian comparison bound the
mean by
$(ta_+)^{4/3} A_{m-i+q}\le\alpha(m-i)+O_*(n^{-2})$.
The Gaussian part for a fixed $g$ has variance at most
$Ct^2\|g\|_1/w^2\le Ct^2\rho$, using the same comparison with zero.

Now range over a net of mesh $2^{-5m}$ for the initial value and
slope of $c$, taking initial values of magnitude at most $C2^i L$
and slopes in $[-1,1]$. There are at most $\exp(C' m)$ tests,
including every cell, band index, sign and frame. A threshold
$C''t\sqrt{\rho m}=O_*(n^{-5/4})$ above the mean handles this list.
For a neighboring chord use the same residual $g$. The two field
terms change by at most $Ct 2^{m-i}\sqrt m\,2^{-5m}$ by
\eqref{point} on enlarged boxes, and the energy is unchanged.
Indeed the original gradient bound $C2^m\sqrt m$ acquires a factor
$2^{-i}$ in the dilated coordinates.
This proves \eqref{chordtail} since the average of $|g'|^2$ is $W_i$
on the cell. The estimate uses horizontal measure throughout.

\emph{A global comparison for the first $i$ bands.}
Put $P_i^0=\av_I tF_{0,i}$.
Let $f_i$ interpolate $f$ on the $i$-cells, so $f_i'=S_i$.
By \eqref{squares}, $\av_I W_i=u_i+O_*(n^{-\sigma})$.
Since $\av_I S_i^2=\av_I S^2-\av_I W_i$, its normalized energy
is $b_i/3+O_*(n^{-\sigma})$. On the whole mesh with
$h=\lfloor l\rfloor 2^i$ steps, compare the supremum of
\[
 -t\av_I X_{0,i}(x,g(x))-\tfrac12\av_I |g'|^2
\]
over pinned polygons $g$ of slope at most $a\rho$ with the unrestricted
white-noise problem on the same mesh.
Lemma~\ref{varcomp} and \eqref{nongrid} give an expected upper bound
$(ta_+)^{4/3}A(h,1)\le b_i+O_*(n^{-2})$.
Here $\log h=i\log2+O(\log n)$. The unnormalized integral has variance
at most $Cl$ by the line covariance estimate of Section~\ref{trace}.
The list of indices and long frames has polynomial size, so concentration
costs $O(t\sqrt{\log n/l})=o(v)$. The case $i=0$ is immediate.
Apply the bound to $g=f_i$. The oscillation bound after
\eqref{projection} costs $Ct$ for passing from the chords to the
original graph at this prefix. Consequently
\begin{equation}\label{prefixestimate}
 P_i^0\ge -4b_i/3-O_*(n^{-\sigma}).
\end{equation}

\emph{Use positivity before taking the second moment.}
Set $D_i=\alpha(m-i)+W_i/2+r_n$ and
$R_i=D_i+t\Pi_i F_{i,m}-H_i$.
By \eqref{chordtail}, $0\le R_i\le 2D_i=O_*(n^{-1})$.
Moreover $\alpha(m-i)=3u_i/2$.
Hence \eqref{squares} implies $\|D_i-2u_i\|_2=O_*(n^{-\sigma})$.
Equations \eqref{meanall} and \eqref{prefixestimate} give
\begin{align*}
 0\le\av_I R_i
 &=2u_i+\av_I tF-P_i^0-\av_I H_i+O_*(n^{-\sigma})\\
 &\le 2u_i-4b/3+4b_i/3+O_*(n^{-\sigma})
 =O_*(n^{-\sigma}),
\end{align*}
where $2u_i=4(b-b_i)/3$ and $\|H_i\|_2\le Ct$.
It follows that
\begin{equation}\label{positiveerror}
 \|R_i\|_2^2\le\|R_i\|_\infty\av_I R_i
 =O_*(n^{-1-\sigma}).
\end{equation}
Since
$t\Pi_i F_{i,m}+2u_i=R_i+H_i+(2u_i-D_i)$,
its $L^2$ norm is $O_*(n^{-(1+\sigma)/2})=O_*(n^{-1.0475})$.
Its mean is $O_*(n^{-\sigma})$ by the stronger bound on $\av_I R_i$.
Subtract the mean at $i$ from that at zero. The result is
$P_i^0+4b_i/3=O_*(n^{-\sigma})$.
This proves both \eqref{mean2} and \eqref{tailcommon} without any
local optimality assumption on $f$.

\paragraph{Step 5. Bound the length of the polygon and iterate.}
Use the length expansion in Proposition~\ref{sharpblock}.
Equations \eqref{productnorm} and \eqref{testpath}, followed by
Lemma~\ref{three}, give
\begin{align*}
 \LL(f)/l
 &=1-Q_f-\tfrac18\av_I S^4+\tfrac12\av_I(tF)^2
     +\tfrac12\sum_i\av_I tF_i(S^2-S_{i+q}^2)+o(v)\\
 &\le 1-b+v/2+(-1/6+8/9-2/9)b^2+v/2+o(v).
\end{align*}
Hence, for any fixed $\zeta>0$, $\exp(-b+(1+\zeta)v)$ is an upper
factor with high probability on any prescribed polynomial list of
long segments. Each edge has horizontal span at least $2^{-m-q}$.

For clarity put $N=JM$ and delete a fixed slot of width
$g=\lceil140\log_2 n\rceil$ per group as in Section~\ref{restore}.
Use only the upper induction of Lemma~\ref{good}.
After dilation each span is at least $2^{g-q}\ge n^{99}$.
The bad-site count uses $n_0=\lceil n(\log n)^4\rceil$ as in
Section~\ref{join2}, since the log dilation is $O(n(\log n)^3)$.
Use $n_0 L$ in place of $nL$ in the shifts, extensions and transverse
connections. Each sweep still fits in a ball of radius $n^{45}$.
The short segments use straight coarse lines, valid since
$t\|X\|_\infty=O_*(n^{-1/2})$. The relative error
$O(n^{-4}+n_0L/n^{30}+n^{-30})$ is $o(v)$ and the endpoint errors
are $o(n^{-12}L)$. Thus the induction gives the upper factor
$\exp(-b+(1+2\zeta)v)$ per retained run.

Here $X_N=\sum_{i=1}^N Z_i$ is again the full unweighted field
and $C(X_N)$ is the crossing distance of Section~\ref{restore}.
There are $J(M-g)$ retained bands and $Jg$ independent omitted bands.
By the conditional expectation argument of that section and Markov's
inequality, with probability bounded below uniformly in $J$,
\[
 \frac{\log C(X_N)}{N\log2}\le
 \frac{\log(8L)}{N\log2}
 +(1-g/M)\big[-\kappa t^{4/3}+(1+2\zeta)t^2\big]
 +\frac{g}{2M}t^2 .
\]
Use Lemma~\ref{base} as $J\to\infty$ at fixed $t$.
Since $t^{4/3}g/M=o(t^2)$, first $t\downarrow0$ and then
$\zeta\downarrow0$ give
$\liminf_{t\downarrow0}t^{-2}(\lambda(t)-\kappa t^{4/3})\ge-1$.
Together with \eqref{lambda2up} this proves the first assertion.

\paragraph{Step 6. Convert the exponent into dimension.}
By \eqref{identity} and \eqref{main2}, $d_\gamma=2+O(\gamma^{4/3})$ and
\[
 d_\gamma
 =2+\frac{\gamma^2}{2}
    +\kappa\gamma^{4/3}d_\gamma^{-1/3}
    -\frac{\gamma^2}{d_\gamma}+o(\gamma^2).
\]
The third term is $2^{-1/3}\kappa\gamma^{4/3}+O(\gamma^{8/3})$.
The two explicit quadratic terms sum to $O(\gamma^{10/3})$.
This proves the second assertion of \eqref{exacteq}.
\end{proof}

In particular, for $\Delta$ and $J$ in Section~\ref{end},
\[
 J(x)=\kappa-x^{2/3}+o(x^{2/3}),\qquad
 \Delta(x)^6=64\kappa^6x^8-384\kappa^5x^{26/3}+o(x^{26/3}).
\]
The argument leaves open a closed form for $\kappa$ and an exact
formula for $d_\gamma$ on $(0,2)$.

\clearpage\paragraph{AI assistance.}
ChatGPT (OpenAI) was used to develop the arguments, draft and revise
this manuscript, and carry out ten internal proof checks. The author
has personally checked and understood parts of the argument. Human
verification is partial.

\end{document}